\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inklink}{RGB}{26,58,112}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The Langlands--Rapoport twist at hyperspecial level},
pdfauthor={Zheyuan Fu},pdfsubject={Arithmetic geometry, research draft, version 5}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{hodgethm}{Theorem}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Qp}{\Q_p}
\newcommand{\Zp}{\Z_p}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\bQ}{\breve{\Q}_p}
\newcommand{\bZ}{\breve{\Z}_p}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\scv}{\mathrm{sc}}
\newcommand{\OO}{\mathcal O}
\newcommand{\GG}{\mathcal G}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Mot}{\mathsf{Mot}_{\mathrm{ab}}}
\newcommand{\CM}{\mathsf{CM}}
\newcommand{\HH}{\mathscr H}
\newcommand{\ttH}{\widetilde H}
\newcommand{\KSZ}{\textup{KSZ}}
\newcommand{\invlim}{\varprojlim}
\DeclareMathOperator{\AM}{AM}

\newcommand{\HHom}{\underline{\operatorname{Hom}}}
\newcommand{\GalQ}{\Gamma_{\Q}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Sch}{\mathcal S}
\newcommand{\ThmCM}{\textup{(CM)}}
\newcommand{\mot}{\mathrm m}
\newcommand{\lr}{\mathrm{LR}}
\begin{document}
\title[The Langlands--Rapoport twist at hyperspecial level]{The Langlands--Rapoport twist at hyperspecial level}
\author[Zheyuan Fu]{Zheyuan Fu}
\address{School of Mathematics, Shandong University, Jinan 250100, P. R. China}
\email{202511781@mail.sdu.edu.cn}
\date{Research draft, version 5, December 20, 2026}
\begin{abstract}
We propose a proof of the Langlands--Rapoport point-set formula at
hyperspecial level, assuming algebraicity of Hodge classes on CM
abelian varieties. For Hodge type we compare two rational fibre
functors on a quotient of the Serre torus. This gives an adelic
lift of the conjugation in the action of the rational isogeny group.
Translation by the inverse lift yields the point-set bijection.
For abelian type the transfer requires control of connected components.
We compute the residual adelic class by comparing a Brauer reciprocity
formula on the quasi-motivic gerb with the CM half-transfer for
relative Frobenius. Its vanishing permits the zero lift in the
construction of Kisin, Shin and Zhu.
\end{abstract}
\maketitle

\section{The point-set problem}\label{sec:problem}

Let $(G,X,p,\GG)$ be an unramified Shimura datum in the sense of Kisin, Shin and Zhu \cite{KSZ}. We use the November 2026 revision throughout. Let $K_p=\GG(\Zp)$, let $E_X$ be the reflex field and let $v\mid p$ be fixed by embeddings $\Qb\hookrightarrow\C$ and $\Qb\hookrightarrow\overline{\Q}_p$. Set $k=\overline{\F}_p$, $q=|\kappa(v)|$, $W=W(k)=\bZ$ and $\bQ=W[1/p]$. Write $\sigma$ for Witt Frobenius. The notation $\Qp^\ur$ refers to the union of the finite unramified extensions, before completion, with ring of integers $\Zp^\ur$. We write $\Sch_{K_p}$ for the tower of canonical smooth models over $\OO_{E_X,(v)}$ as the prime-to-$p$ level varies. We use the $q$-Frobenius $\Phi$ of \cite[\S 2.4]{KSZ}.

For an admissible morphism $\phi$ from the quasi-motivic Galois gerb
to the neutral gerb of $G$, let $I_\phi$ be its automorphism group.
The monoidal isomorphism in the definition of admissibility must be
\emph{continuous} \cite[Definition 2.4.2(i) and Remark 2.4.3]{KSZ}. Put
\begin{equation}\label{eq:LR}
 S(\phi)=\invlim_{K^p}
 I_\phi(\Q)\backslash\bigl(X_p(\phi)\times X^p(\phi)/K^p\bigr).
\end{equation}
The two factors consist of the allowed lattices at $p$ and the restricted product of trivializations away from $p$, respectively. The diagonal action comes from the actual localizations of the rational group. The point-set conjecture asks for a $\Phi^\Z\times G(\A_f^p)$-equivariant bijection
\begin{equation}\label{eq:target}
 \Sch_{K_p}(k)\ \simeq\ \coprod_{[\phi]\in\AM(G)/{\sim}} S(\phi),
\end{equation}
where $\sim$ denotes conjugacy. This is the formulation of \cite[Conjecture 2.5.8]{KSZ} of the conjecture originating in \cite{LR}. The compactly supported cohomology requirement is supplied by \cite[Theorem 2.5.7]{KSZ} for abelian type.

\subsection{Results and status}
We isolate the following input throughout the motivic argument.
\begin{quote}
\textbf{(CM)} Rational Hodge classes on complex abelian varieties of CM type are algebraic.
\end{quote}
We take this statement from \cite[Theorem I]{HS} as an explicit input. The motivic consequences used below are those of Milne \cite{Gerbes,RTC,HTS}. Our objective is the special-fibre problem in \cite[3.14]{HTS}. It does not require the existence of relative numerical motives over arbitrary bases.

\begin{hodgethm}[Hodge type]\label{main:hodge}
Assume \ThmCM. For every unramified Shimura datum of Hodge type
in the setting of \cite{KSZ}, the hyperspecial tower admits a
$\Phi^\Z\times G(\A_f^p)$-equivariant bijection \eqref{eq:target}.
For the pairing of isogeny classes with conjugacy classes constructed
in the proof of \cite[Theorem 5.9.9]{KSZ} from diagonal special pairs,
the ordinary twist class in $H(\phi)$ is trivial.
\end{hodgethm}

\begin{mainthm}[Abelian type]\label{main:full}
Assume \ThmCM. For every unramified Shimura datum of abelian type in
the setting of \cite{KSZ}, the hyperspecial tower admits a
$\Phi^\Z\times G(\A_f^p)$-equivariant bijection \eqref{eq:target}.
\end{mainthm}

Theorem~\ref{main:hodge} has a separate proof in
Section~\ref{sec:frames}. It uses neither the period calculation
nor the transfer to abelian type. We explain why the extra work
is needed for Theorem~\ref{main:full}. In \cite[Theorem 5.10.8 and
\S 6.1.2]{KSZ} the rational subgroup acting on the two local
factors in \eqref{eq:LR} may be conjugated by an element
$\tau\in I_\phi^\ad(\A_f)$. A lift to $I_\phi(\A_f)$ suffices to
remove this conjugation as an action on points. The lift may act
nontrivially on connected components. For the transfer we must
control the finer class attached to a marking. To do this we
compute a discrepancy before passing to either quotient.
We use one fixed universal special morphism for all the local frames.

\begin{mainthm}[Torus comparison]\label{main:period}
Assume \ThmCM. For a finite Galois CM field $F_0$ containing an imaginary quadratic field split at $p$, put $C_{F_0}=S_{F_0}/P_{F_0}$ as in \eqref{eq:quotient}. The discrepancy of the motivic and gerb fibre functors on $\Rep(C_{F_0})$ is trivial in
\[
  C_{F_0}(\A_f)\big/
  \bigl(C_{F_0}(\Q)\cdot\pi_{F_0}(S_{F_0}^\circ(\Zp))\bigr).
\]
Here the second factor in the denominator is supported at $p$. The discrepancy is defined in Section~\ref{sec:char}.
\end{mainthm}

The two arguments share the specialization of rational tensors in
Lemma~\ref{lem:tensors}, the comparison of automorphism groups in
Proposition~\ref{prop:aut}, and the construction of toric frames in
Lemma~\ref{lem:torus}. Proposition~\ref{prop:frame} gives the lift
needed for Theorem~\ref{main:hodge}. Sections~\ref{sec:char}--\ref{sec:half}
address Theorem~\ref{main:period} one character at a time.
Section~\ref{sec:transfer} uses both Proposition~\ref{prop:frame}
and Theorem~\ref{main:period} to treat the refined class and prove
Theorem~\ref{main:full}.

\smallskip
\noindent\emph{Status and scope.}
These are proposed results in a research draft. The comparisons
with the normalized local frames and the reciprocity argument
require independent verification. We use the range of primes in
the cited integral-model results, including $p=2$. The argument
concerns hyperspecial level for data of abelian type. It does not
address arbitrary parahoric level or construct a moduli space of
motives over general mixed-characteristic bases.

\subsection{Conventions}
A character of a CM Hodge structure of bidegree $(a,b)$ has the two filtration indices $a,b$. Write $\mu$ for the cocharacter used in \cite[\S 1.5.3, footnote 3]{KSZ}. Thus if the homomorphism there has eigencharacter $z^a\bar z^b$, the cocharacter has exponent $-a$. Equivalently, on using the Hodge action $z^{-a}\bar z^{-b}$ one takes the first cocharacter without a further inversion. We use $H^1$ and the dual $V^\vee$ of a symplectic homology representation $V$. The lattice condition on crystalline cohomology is $-\mu$. In the coordinates of \cite[Proposition 5.4.6 and Remark 5.4.7]{KSZ} the passage to the convention of \cite{Kisin} is
\[
  (\delta,g,j)\longmapsto(\sigma(\delta),\sigma(g),\sigma(j)).
\]
This identifies the affine Deligne--Lusztig sets $X_{-\mu}(\delta)$ and $X_{\sigma(-\mu)}(\sigma(\delta))$. With $K_0=\GG(W)$ our notation for either set is
\[
 X_\nu(b)=\{gK_0\in G(\bQ)/K_0\mid g^{-1}b\sigma(g)\in K_0 p^\nu K_0\}.
\]
We use the dominant representative in the relative position condition. The displayed change follows by applying $\sigma$ to the membership test. The Frobenius acting on the set is the $[\kappa(v):\F_p]$th iterate of $b\sigma$. Diagonal actions are on the left and changes of frame are on the right.

\section{Two rational fibre functors on a quotient torus}\label{sec:quotient}
\subsection{Finite levels}
Let $F$ be a Galois CM field containing an imaginary quadratic field split at $p$. We can always enlarge a finite collection of CM fields to such an $F$. Put $\Gamma=\Gal(F/\Q)$, let $c$ be complex conjugation and $D$ the decomposition group at the fixed prime over $p$. Write $d=|D|$. Then $c\notin D$. Denote the finite Serre and Weil-number tori by $S_F,P_F$ and their quotient by $C_F$. They fit into
\begin{equation}\label{eq:quotient}
 1\longrightarrow P_F\xrightarrow{j_F} S_F\xrightarrow{\pi_F} C_F\longrightarrow1.
\end{equation}
We use the character descriptions of \cite[\S 3]{Gerbes}. They give
\begin{align*}
 X^*(S_F)&=\{f:\Gamma\to\Z\mid f(g)+f(cg)=m(f)\text{ independent of }g\},\\
 X^*(P_F)&=\{((n_x)_{x\in\Gamma/D},m)\in\Z^{\Gamma/D}\times\Z:
                      n_x+n_{cx}=dm\}.
\end{align*}
In the second line $n_x$ is $d$ times the slope at the place $x$ of a stable Weil number. The restriction
\begin{equation}\label{eq:ST}
 j_F^*(f)=\bigl((\textstyle\sum_{g\in x}f(g))_x,m(f)\bigr)
\end{equation}
is onto, by prescribing values of the specified sum on one coset in each conjugate pair and extending by the weight relation. Write $e$ for evaluation at $1$ as a cocharacter of $S_F$, and $w=e+ce$. Use $\mu_S=-e$. In particular $w$ grades a representation by cohomological weight. We shall also use the presentation
\begin{equation}\label{eq:serre}
 1\to R_{F^+}\xrightarrow{x\mapsto (x,N(x)^{-1})}
 R_F\times\Gm\xrightarrow{(y,t)\mapsto [y]w(t)} S_F\to1,
 \qquad R_M=\Res_{M/\Q}\Gm .
\end{equation}
The torus $C_F$ has weight zero since $w$ factors through $P_F$.

For the rest of this section and in Sections~\ref{sec:compare}--\ref{sec:frames},
let $(G,X,p,\GG)$ be an auxiliary unramified datum of Hodge type.
Write $G_{\Z_{(p)}}$ for the reductive model of $G$ over $\Z_{(p)}$
whose base change to $\Zp$ is $\GG$. As in \cite[\S 5.1.1]{KSZ},
choose a Hodge embedding $(G,X)\hookrightarrow
(\operatorname{GSp}(V,\psi),\mathfrak H^\pm)$ and a
$\psi$-self-dual $\Z_{(p)}$-lattice $V_{\Z_{(p)}}\subset V$ such
that the representation on $V$ extends to a closed immersion
$G_{\Z_{(p)}}\hookrightarrow\operatorname{GL}(V_{\Z_{(p)}})$.
Thus $K_p$ preserves $V_{\Z_{(p)}}\otimes_{\Z_{(p)}}\Zp$.

A special datum $s=(T,i,h)$ consists of a rational maximal torus with inclusion $i:T\to G$ and $ih\in X$. In Hodge type it is cuspidal by \cite[Lemma 1.5.7]{KSZ}. For $F$ sufficiently large there is a unique map
\[
 r:S_F\to T,\qquad r(-e)=\mu_h .
\]
In fact the map on $R_F$ induced by $-\mu_h$ factors through $S_F$ by the rational weight relation and centrality of $c$ on the splitting field. The conjugates of $e$ generate. We distinguish $r$ from its composite $\rho=i r$.

\subsection{The motivic functor}
Under \ThmCM, let $\Mot(k)$ be the semisimple Tannakian category generated by $h^1$ of abelian varieties and Tate objects, with numerical correspondences, projectors split and the standard change of the commutativity constraint. Use the fixed place for the reduction
\[
 M_F:\Rep_\Q(S_F)\longrightarrow \CM(\Qb)\longrightarrow\Mot(k).
\]
The first arrow is given by the Betti description of CM motives. By \cite[\S\S 3--7]{Gerbes}, \cite[Theorems 3.4 and 3.7 and (17)]{RTC} and \cite[\S\S 2--3]{HTS}, the band image on this functor is $j_F(P_F)$, the reduction respects polarizations, and the realizations are the usual ones. Thus every $U\in\Rep(C_F)$, regarded as an $S_F$-representation, has trivial inertia after reduction. Define
\begin{equation}\label{eq:mot}
 \omega_{\mot,F}(U)=\Hom_{\Mot(k)}(\mathbf1,M_F(U)).
\end{equation}
The evaluation map $\mathbf1\otimes\omega_{\mot,F}(U)\to M_F(U)$ is an isomorphism. Indeed this holds over a splitting field of the gerbe by the trivial band action and hence descends. In particular \eqref{eq:mot} is a rational fibre functor. In each realization it gives the canonical constant realization of the reduced object.

\subsection{The gerb functor}
Use the universal special morphism of \cite[\S 2.2.9]{KSZ} with $\mu_S=-e$ and denote it by $\Psi_F$. Its band image in $S_F$ is again $j_F(P_F)$. To check this with signs, the pullback of $f$ to the quasi-motivic band is given by the constant value $m(f)$ at infinity and $-\sum_{g\in x}f(g)$ at the places over $p$. These are the functions obtained from \cite[(3.1.11)--(3.1.12)]{Kisin}. The two sums of entries add to zero. This is the injection of the stable Weil-number character group followed contravariantly by \eqref{eq:ST}, as in \cite[\S\S 2.2.11--2.2.13]{KSZ}. The negative sign at $p$ is the sign of the band. It is opposite to the slope in the isocrystal.

It follows that $\pi_F\Psi_F$ descends to an ordinary $C_F$-valued Galois cocycle, say $u_\gamma$. Define
\begin{equation}\label{eq:lr}
  \omega_{\lr,F}(U)=
  \{v\in U_{\Qb}: u_\gamma\gamma(v)=v\text{ for all }\gamma\in\GalQ\}.
\end{equation}
The continuity condition ensures ordinary finite Galois descent for each representation. The construction of both functors commutes with the transition maps of \eqref{eq:quotient} when $F$ is enlarged. On the gerb side this follows from using one universal $\psi$ as in \cite[\S 2.2.9]{KSZ}.

\subsection{Specialization of defining tensors}
For later use put $M_s=M_F\circ\rho^*$ and $\phi_s=\rho\Psi_F$. The object $M_s(V^\vee)$ is $h^1(A_{x_s})$ at the special reduction $x_s$. We explain why the defining tensors are the same in these two uses of reduction.

\begin{lemma}[Specialization of tensors]\label{lem:tensors}
Assume \ThmCM. Take finitely many CM abelian varieties over $\Qb$,
including the abelian variety at the special point $s$ if desired.
Let $f$ be a rational Hodge map between tensor constructions on
their $H^1$'s. Work over a common number field over which the
varieties have good reduction at the chosen place and $f$ is defined
as a correspondence, completing there for the $p$-adic comparison.
The realizations of the motivic reduction of $f$ are obtained
away from $p$ by Betti--\'etale comparison and smooth proper base
change, and at $p$ by applying $D_{\rm cris}$ to its $p$-adic
realization and using good-reduction comparison. This includes duals,
Tate twists and direct summands. In particular, on $M_s(V^\vee)$
the resulting tensors are the rationalizations of the tensors at
$x_s$ of \cite[\S 5.1]{KSZ}.
\end{lemma}
\begin{proof}
\emph{Reduction to cycles.}
We can work simultaneously with any finite list of maps.
Move each source to the target by duality. Polarizations identify
the dual of $H^1$ with $H^1(1)$, and external cup products identify
tensor products with K\"unneth summands on products of the given
varieties. We thus have classes in $H^{2j}(X,\Q(j))$ for products
$X$ of CM abelian varieties. If summands are specified we include
their projectors, working first with the maps on the ambient words
obtained by composing with the given inclusions and projections.

By \ThmCM\ each class has a representative $Z$ with rational
coefficients. It can be chosen over $\Qb$. Indeed, spread its
finitely many components in the constant variety over a finitely
generated $\Qb$-algebra inside $\C$. After shrinking the integral
base, the families are flat of the required codimension and the
base is smooth. The fibre classes are sections of the constant
Betti local system on its connected complex locus. Evaluating at
a $\Qb$-point preserves the class. Choose a common number field of
definition for all the data and enlarge it to obtain good reduction
at our chosen place. Write $L$ for the completion, $\kappa$ for its
residue field, $L_0=W(\kappa)[1/p]$, and $\mathcal X/\OO_L$ for the
smooth proper product model. Put $X_0=\mathcal X_\kappa$ and
$Z_0=\operatorname{sp}(Z)$, using the special fibre of the flat
closure component by component, with multiplicities.

Under \ThmCM\ the algebraic theory of rational Tate classes gives
the reduction functor of \cite[proof of Theorem 3.4 and (17)]{RTC}.
The specialization on its realizations is the one preceding
\cite[Definition 3.1]{RTC}. For $\ell\ne p$, compatibility of
cycle classes with smooth proper specialization identifies the
class of $Z$ with that of $Z_0$. For instance, on the projective
regular product model resolve the structure sheaf of each flat
closure by a bounded complex of vector bundles. Flatness makes
both derived restrictions ordinary fibre restrictions. The degree
$j$ part of their Chern character gives the codimension-$j$ cycle
classes with multiplicity by \cite[Example 15.3.6]{Fulton}, and
the Chern classes commute with smooth proper base change.
We check the comparison at $p$
over $L_0$ before extending to $\bQ$.

\smallskip
\noindent\emph{The two comparisons at $p$.}
Write $U=H^{2j}_{\rm \acute et}(X_{\overline L},\Qp)(j)$ and
$D=H^{2j}_{\rm cris}(X_0/W(\kappa))[1/p](j)$. Use the normalization
in which the Tate line of twist one is dual to $H^2(\mathbb P^1)$.
The comparison maps used here have directions
\[
 \gamma_{\rm cris}: D_{\rm cris}(U)\xrightarrow{\sim}D,\qquad
 \gamma_{\rm BO}: D\otimes_{L_0}L
          \xrightarrow{\sim} H^{2j}_{\rm dR}(X_L/L)(j).
\]
The first is obtained by taking Galois invariants of the good-reduction
period map. The second is the Berthelot--Ogus comparison.
For the algebraic class $t_p=\operatorname{cl}_{p,\rm \acute et}(Z)$
the invariant vector $t_p\otimes1$ defines a vector $t_D$ in
$D_{\rm cris}(U)$. Let $t_{\rm dR}=\operatorname{cl}_{\rm dR}(Z)$.
The compatibility of the crystalline and de Rham period maps, and
the de Rham comparison for the class, give
\begin{equation}\label{eq:period-class}
 \gamma_{\rm BO}\bigl(\gamma_{\rm cris}(t_D)\otimes1\bigr)
       = t_{\rm dR}.
\end{equation}
See \cite[\S 5.1(3)--(5)]{Blasius} and
\cite[\S\S 1.6--1.10, Lemma 1.11 and Proposition 1.13]{MP}.
Explicitly, after extending to $B_{\rm dR}$ the composite is
$\gamma_{\rm dR}$ on $t_p\otimes1$, and the equality descends
since $L\hookrightarrow B_{\rm dR}$. The untwisted rational
crystalline period maps of Faltings, Tsuji and Nizio\l{} agree
by \cite[Corollary 6.2]{Niziol}. Compatibility with products
and the normalization on $\mathbb P^1$ give the same identification
on tensor constructions with Tate twists.

Independently, the specialization square at the start of
\cite[\S 9.2]{MaulikPoonen}, with $\sigma_{\rm cris}=\gamma_{\rm BO}^{-1}$
on the underlying cohomology spaces, gives
\begin{equation}\label{eq:cycle-square}
 \gamma_{\rm BO}^{-1}(t_{\rm dR})=
      \operatorname{cl}_{\rm cris}(Z_0)\otimes1.
\end{equation}
This is the direction from an existing generic cycle to its special
fibre. It uses no variational Hodge conjecture. Equations
\eqref{eq:period-class} and \eqref{eq:cycle-square}, and faithful
scalar extension $L_0\to L$, yield
\[
 \gamma_{\rm cris}(t_D)=\operatorname{cl}_{\rm cris}(Z_0)
 \quad\text{in }D.
\]
This also proves independence of the algebraic representative
on realizations. The argument allows ramification of $L/\Qp$.
The comparison statements in \cite[\S 1]{MP} used here concern
good reduction with perfect residue field of characteristic $p>0$.

\smallskip
\noindent\emph{Returning to the defining tensors.}
Products, duality, permutations and contractions commute with these
comparisons. Applying the assertion to the projectors gives it on
their images. The identification
$\Hom(U_1,U_2)=\Hom(\mathbf1,U_1^\vee\otimes U_2)$
then recovers the original maps by contraction. The comparisons are functorial under
further finite extensions. Thus they hold on the whole tensor
category by considering finite diagrams one at a time.

For the lift of $x_s$, take the Betti trivializations of
\cite[\S 5.5.1]{KSZ}. By \cite[(5.1.4.1) and the paragraph
following it]{KSZ} the comparison on the integral $H^1$ induces
precisely the rational crystalline comparison on inverting $p$.
The tensor denoted there by $s_{\alpha,0,x_s}$ is the image of
the generic tensor under this construction. Rationalizing and
using the preceding calculation on $H^1$ tensor words therefore
identifies it with the realization of $M_s(s_\alpha)$.
The same Betti identification gives the prime-to-$p$ assertion.
This applies separately to every tensor in the maximal family of
\cite[\S 5.1.1]{KSZ}. The integral input at $p=2$ is the one
specified in \cite[\S 5.1.4]{KSZ}. The conclusion of this lemma
is rational and does not assign an integral lattice to an arbitrary
algebraic correspondence.
\end{proof}

\section{Comparison on the quotient}\label{sec:compare}
The construction of the $p$-adic frames used below is proved
in Lemma~\ref{lem:torus}. Its proof uses Section~\ref{sec:quotient}
and the local constructions of \cite{KSZ} alone.
Write $\mathcal B_F=\Isom^\otimes(\omega_{\lr,F},\omega_{\mot,F})$. This is a $C_F$-torsor. We will need a rational point with a prescribed property at \emph{every} finite place. Local solubility of this torsor alone would not give that property.

\subsection{Local origins}
A frame identifies a reference vector space with a realization. Write $y_{\mot}$ and $y_{\lr}$ for frames in that order. On the quotient, in their coordinates a map from the second functor to the first is given by $y_{\mot}^{-1}\beta y_{\lr}$.

\begin{lemma}[Local comparisons at finite CM levels]\label{lem:local}
There are points $\beta^0_{F,v'}\in\mathcal B_F(\Q_{v'})$ for all places $v'$. The following choices can be made compatibly over any given finite tower by first choosing at its top and projecting.
\begin{enumerate}
\item Take one adelic neutral gerb frame on $S_F$, including its $p$-component. At each finite $\ell\ne p$ take the map with matrix $1$ in the Betti frame after good reduction and the corresponding gerb frame. These choices give a prime-to-$p$ adelic point.
\item At $p$ take an integral crystalline torus frame and the $p$-component of the same neutral gerb frame. If $d_S\sigma$ and $b_S\sigma$ are the respective Frobenius operators in these frames, there is $a_0\in S_F^\circ(W)$ such that
\begin{equation}\label{eq:a0}
 b_S=a_0^{-1}d_S\sigma(a_0).
\end{equation}
Use $\pi_F(a_0)$ as matrix after extension to $\bQ$. Here the superscript $\circ$ denotes the connected N\'eron model.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $S=S_F$, $C=C_F$ and $\pi=\pi_F$. A local point of the torsor
is a tensor isomorphism from $\omega_{\lr,F}$ to $\omega_{\mot,F}$
after scalar extension. We construct it on $\Rep(C)$ in each case.

\smallskip
\noindent\emph{The finite places away from $p$.}
Fix one neutral adelic gerb frame for $(S,-e)$ in the sense of
\cite[Proposition 3.6.7]{Kisin} and \cite[\S 5.6.4]{KSZ}. We give
the construction and its functoriality in Lemma~\ref{lem:torus}.
For $U\in\Rep(C)$, evaluation in \eqref{eq:mot} identifies its
realization after reduction with
$\omega_{\mot,F}(U)\otimes\Q_\ell$. Betti comparison and smooth
proper base change give a tensor frame $y_{\mot,\ell}$ from
$U_{\Q_\ell}$ to this space. On the other side the local section
of the gerb computes ordinary descent because the band acts
trivially. If $y'_\ell$ is the chosen gerb frame, its image
$\pi(y'_\ell)$ satisfies
\[
  u_\gamma\,\gamma(\pi(y'_\ell))=\pi(y'_\ell)
            \qquad(\gamma\in\Gamma_{\Q_\ell}),
\]
where $u$ denotes the localized cocycle in \eqref{eq:lr}.
It therefore induces a frame $y_{\lr,\ell}$ from $U_{\Q_\ell}$
to $\omega_{\lr,F}(U)\otimes\Q_\ell$. We take
$\beta^0_{F,\ell}=y_{\mot,\ell}y_{\lr,\ell}^{-1}$.

To check the restricted product condition, use a faithful
$C$-representation with a finite tensor presentation and fix
rational bases. The evaluation isomorphism on constant summands
and its inverse are given by finitely many rational algebraic
correspondences. Their cycle classes and the projectors preserve
the chosen lattices outside finitely many primes, by clearing
denominators and using integral comparison away from $p$.
On the gerb side use \cite[\S\S 2.4.6--2.4.7]{KSZ} and the
restricted product defining the frame. On the quotient, the
rational basis for \eqref{eq:lr} and its inverse in split coordinates
are integral outside finitely many primes of a finite splitting
field. This gives an adelic point away from $p$.

\smallskip
\noindent\emph{The real place at a finite CM level.}
Let $\mathcal T_F$ be the CM Tate subcategory corresponding to
$\Rep_\Q(S)$ and $\mathcal R_F$ the full Tate subcategory of
$\Mot(k)$ generated by $M_F(\mathcal T_F)$. Both are closed under
direct summands. The Tate object belongs to $\mathcal T_F$,
represented in $X^*(S)$ by the constant function $g\mapsto-1$. For each CM type of $F$ take one polarized abelian variety of
that type up to isogeny. The sum of their $H^1$'s is a tensor
generator of $\mathcal T_F$.
Indeed its characters include the CM-type indicators. Differences
of indicators differing at a single conjugate pair generate the
weight-zero lattice, and one indicator has weight one. Thus the
representation is faithful. Its reduction generates $\mathcal R_F$
as a Tate category and is nonzero of weight one.

Extend these two categories to $\R$ and split idempotents. Both
resulting Tate triples are algebraic, since they have tensor
generators, and both satisfy $w(-1)\ne1$ by the weight-one objects.
The polarizations used here are those on the real scalar extensions.
Betti realization preserves the CM polarization by
\cite[\S 1, Proposition 1.1]{Pol}, and reduction preserves it by
\cite[Theorem 3.7(b)]{RTC}. These compatibilities restrict to
the indicated Tate subcategories, with the induced forms on
orthogonal summands.

Let $\mathcal V$ be the category of graded complex vector spaces
with an antilinear operator squaring to $(-1)^j$ in degree $j$
as in \cite[Example 5.3]{DM}. Apply \cite[Proposition 5.20]{DM}
first to $(\mathcal R_F)_\R$ to obtain its polarized realization
in $\mathcal V$. On $(\mathcal T_F)_\R$ compare the composite
through reduction with Betti realization followed by the functor
of \cite[Example 5.21]{DM}. They preserve the Tate structure and
polarization, so the uniqueness in Proposition 5.20 gives a
tensor isomorphism. These applications take place at finite level,
before restricting to the weight-zero category.

For $U\in\Rep(C)$, evaluation in \eqref{eq:mot} identifies the
first realization with $\omega_{\mot,F}(U)\otimes\C$ with ordinary
conjugation. Write $h_F$ for the Hodge action in the convention of
\cite[\S 2.31 and Example 5.21]{DM}. In Betti coordinates the second
has antilinear operator $v\mapsto h_F(i)\bar v$. On a summand
of type $(a,b)$ the scalar is $i^{-a}(-i)^{-b}=(-1)^a i^{a+b}$.
Consequently
\[
  h_F(i)=e(-1)w(i),\qquad \pi(h_F(i))=\pi(e(-1)).
\]
The inverse Hodge convention gives the same element on $C$,
since $\pi w=1$ and $e(-1)$ has order dividing two.
In particular the real fibre functor on the motivic side is
tensor-isomorphic to the fixed vectors of
$v\mapsto \pi(e(-1))\bar v$ on $U_\C$. See also the real
localization of the motivic morphism in \cite[\S 7, before 7.1]{Gerbes}.

To compute the other descent, let $\varepsilon_F$ be the coordinate
cocharacter at the identity of $R_F$ and use the universal morphism
for $(R_F,\varepsilon_F)$. Map $R_F$ to $S$ by $t\mapsto[t]^{-1}$
in \eqref{eq:serre}, so that $\varepsilon_F$ maps to $-e$.
Write $t\rtimes c$ for the image, before this last map, of the
standard lift of complex conjugation in the real Weil group.
Its square is the image of $-1$ under the band map at infinity.
By \cite[(3.1.12)]{Kisin},
\[
  t\,c(t)=(-\varepsilon_F-c\varepsilon_F)(-1)
         = t_0\,c(t_0),\qquad t_0=\varepsilon_F(-1).
\]
Here $c$ acts on $R_F(\C)$ by real descent. The ratio $t/t_0$
is a cocycle, and $H^1(\R,R_F)=0$ by Hilbert~90. Conjugating
by a point of $R_F(\C)$ thus replaces $t$ by $t_0$.
Its image in $C$ is $\pi(e(-1))$. The band disappears there,
so \eqref{eq:lr} has exactly the real descent just computed,
up to tensor isomorphism. This gives $\beta^0_{F,\infty}$.

\smallskip
\noindent\emph{The place $p$.}
Use the integral crystalline frame of Lemma~\ref{lem:torus} and
the $p$-component of the \emph{same neutral frame} chosen above.
The latter conjugates the localized gerb morphism to an unramified
one. Evaluate that morphism on $d_\sigma$ over $\Qp^\ur$, and then
extend its isocrystal to $\bQ$. This uses no embedding of
$\overline{\Q}_p$ into $\bQ$. By \cite[Corollary 4.4.15 and
\S 5.6.4]{KSZ} the two frames satisfy
\[
 w_S(d_S)=w_S(b_S)=[-\mu_S]\quad\text{in }X_*(S)_{\mathcal I_p}.
\]
Here $\mathcal I_p$ denotes inertia. The second equality uses
the neutral orbit condition. Equality in inertia coinvariants gives
$b_Sd_S^{-1}\in S^\circ(W)$. Solve
$a_0^{-1}\sigma(a_0)=b_Sd_S^{-1}$ in this group. Modulo $p$
this is Lang's theorem on the connected special fibre. Given
a solution modulo $p^m$, smoothness gives a lift modulo $p^{m+1}$.
Its error lies in the vector group kernel, where the correction
equation is again Lang's equation. Completeness gives a compatible
limit. Since $S$ is commutative this is \eqref{eq:a0}.

For each $U\in\Rep(C)$ the matrix $\pi(a_0)$ intertwines
$\pi(b_S)\sigma$ with $\pi(d_S)\sigma$. On the geometric side
evaluation on constant summands identifies the fixed vectors
with $\omega_{\mot,F}(U)\otimes\Qp$. On the gerb side the band
acts trivially, so a sufficiently divisible $n$ gives
$(\pi(b_S)\sigma)^n=\sigma^n$ on this representation by
\cite[Lemma 2.2.4(ii)]{KSZ}. Its fixed vectors under
$\pi(b_S)\sigma$ are therefore defined over
$\bQ^{\sigma^n=1}=\Q_{p^n}$. In the unramified coordinates
inertia acts by scalar descent, and the remaining invariance
condition is precisely invariance under $\pi(b_S)\sigma$.
After this finite descent we can view the vectors in
$U_{\overline{\Q}_p}$. Multiplication by $\pi(y'_p)$, where
$y'_p$ is the original gerb frame, identifies them with the
twisted invariants in \eqref{eq:lr} over $\Qp$, since conjugation
by $(y'_p)^{-1}$ gave the unramified coordinates.
The intertwiners are tensor-compatible and hence define
$\beta^0_{F,p}$ over $\Qp$.

\smallskip
\noindent\emph{Projection.}
For a finite tower make all choices at its top. Restrict the
tensor isomorphisms along pullback of representations. The
geometric frames project by Lemma~\ref{lem:torus}, the neutral
class projects by \cite[Proposition 3.6.7]{Kisin}, and the maps
of connected N\'eron models carry $a_0$ to solutions of
\eqref{eq:a0} at the lower levels. The real isomorphism restricts
as well. This gives the asserted compatibility.
\end{proof}

\newpage
\enlargethispage{1.65\baselineskip}
\subsection{Two changes of level}
\begin{lemma}\label{lem:killing}
Localization is injective on $H^2(\Q,P_F)$ and $H^1(\Q,S_F)$. If $B/F$ is a Galois CM enlargement as above with even relative local degree at $p$, then
\[
 H^1(\Q_{v'},P_B)\longrightarrow H^1(\Q_{v'},P_F)
\]
is zero at every place.
\end{lemma}
\begin{proof}
Use \cite[Proposition 3.5(b)]{Gerbes} for the first group. For the second use \eqref{eq:serre}, Hilbert 90 and the Brauer local-global theorem for $F^+$. For the last claim let $B(w)$ be the fixed field of the chosen decomposition group over $p$. Dualizing the formula for $X^*(P_B)$ gives
\[
 1\longrightarrow R_{B(w)^+}\longrightarrow R_{B(w)}\times\Gm
       \longrightarrow P_B\longrightarrow1.
\]
The injection on the left has second coordinate the inverse norm to the power $d_B$, the local degree of $B$ at $p$. Thus local $H^1$ embeds into $\Br(B(w)^+\otimes\Q_{v'})$ with image split by $B(w)$ and killed by two. The transition on this Brauer group is corestriction multiplied by $d_B/d_F$, by \cite[(26)--(28) and Remark 3.11]{Gerbes}. Indeed a slope numerator at $F$ is multiplied by this degree ratio at each place above it. This proves the assertion.
\end{proof}

\begin{prop}\label{prop:compare}
For every $F$ as above there is a $\beta_F\in\mathcal B_F(\Q)$ whose coordinates in the frames of Lemma~\ref{lem:local} are
\begin{equation}\label{eq:a}
 \pi_F(z_\ell)\quad(\ell\ne p),\qquad \pi_F(a)\quad(p),\qquad
 a=a_0 z_p,\qquad z=(z_\ell)_\ell\in S_F(\A_f).
\end{equation}
The formula at $p$ is over $\bQ$.
\end{prop}
\begin{proof}
Choose $B'/B/F$ with both relative local degrees even at $p$. Sufficiently high real $2$-power cyclotomic layers work. For odd $p$ its order modulo $2^a$ up to sign is an unbounded power of two, and at $2$ use total ramification. Choose local origins at $B'$ and project.

First, the image of $[\mathcal B_{B'}]$ in $H^2(\Q,P_{B'})$ vanishes by the two lemmas. Lift the class to $H^1(\Q,S_{B'})$. Every localization of this lift comes from $H^1(\Q_{v'},P_{B'})$ by the local origins. Projection to $B$ therefore makes the lift everywhere locally trivial. It is zero globally by Lemma~\ref{lem:killing}. Hence $\mathcal B_B$ has a rational point $\beta_B$.

Second, project $\beta_B$ to $\beta_F$. At each finite place the discrepancy between $\beta_B$ and its local origin lies in $C_B(\Q_{v'})$. The obstruction to lifting this discrepancy to $S_B(\Q_{v'})$ lies in $H^1(\Q_{v'},P_B)$. Its projection vanishes by the second change of level. Thus the projected discrepancy has a lift $z_{v'}\in S_F(\Q_{v'})$. At almost all primes the discrepancy is integral by Lemma~\ref{lem:local} and rationality of $\beta_F$. There the sequence of tori extends over the integers and integral points lift by Lang's theorem and smoothness. Taking these integral lifts proves \eqref{eq:a}.
\end{proof}

\subsection{Groups of automorphisms}
With $s$ of Hodge type put $D_\rho=Z_G(\rho j_F(P_F))$. Conjugation through $\rho$ gives an action of $S_F$ on $D_\rho$ which factors through $C_F$. For a rational fibre functor $\omega$ on $\Rep(C_F)$ let $ {}^\omega D_\rho$ denote application of $\omega$ to this group, using its coordinate algebra as a union of finite-dimensional subrepresentations.

\begin{prop}[Automorphism groups and local conjugation]\label{prop:aut}
There are natural isomorphisms of affine group schemes over $\Q$
\[
 I_{x_s}\simeq\Aut^\otimes(M_s)\simeq{}^{\omega_{\mot,F}}D_\rho,
 \qquad I_{\phi_s}\simeq{}^{\omega_{\lr,F}}D_\rho .
\]
The comparison $\beta_F^{-1}$ induces an isomorphism $f_s:I_{x_s}\to I_{\phi_s}$. In the frames of Lemma~\ref{lem:local}, the map $f_s^{-1}$ on the two copies of $D_\rho$ is $\Int(\rho(z_\ell))$ over $\Q_\ell$ for $\ell\ne p$ and $\Int(\rho(a))$ over $\bQ$, with the notation of \eqref{eq:a}.
\end{prop}
\begin{proof}
Put $L=\rho^*(V^\vee)$, $A=A_{x_s}$ and $H=M_F(L)=h^1(A)$. We view $P_F$ as a subgroup of $S_F$ by $j_F$. For any $S_F$-representation $U$ there is a canonical identification
\begin{equation}\label{eq:aut-invariants}
 \omega_{\mot,F}(U^{P_F})\xrightarrow{\ \sim\ }
 \Hom_{\Mot(k)}(\mathbf1,M_F(U))
\end{equation}
induced by $U^{P_F}\hookrightarrow U$. Indeed, choose a complement to $U^{P_F}$ as an $S_F$-module. Its image under $M_F$ admits no nonzero map from $\mathbf1$, since in a geometric fibre the image of such a map would be fixed by the band, whose image is $P_F$. On $U^{P_F}$ the assertion is \eqref{eq:mot}. This argument also shows that \eqref{eq:aut-invariants} commutes with tensor products of invariant vectors and with contractions. In particular, with the conjugation action on $E=\End_{P_F}(L)$, we have an isomorphism of algebras
\[
 \omega_{\mot,F}(E)\simeq\End_{\Mot(k)}(H).
\]

\smallskip
\noindent\emph{The motivic group.}
Let $t_\alpha$ be defining tensors for $G$ on $V^\vee$, with $t_\alpha$ in the corresponding tensor construction $U_\alpha$ on $L$ after restriction. They are $S_F$-invariant. We may use finitely many equations to cut out $G$ since the coordinate ring of $\operatorname{GL}(L)$ is Noetherian. The group of units $E^\times$ acts on $U_\alpha^{P_F}$, using inverse duals on dual factors. The equations $g t_\alpha=t_\alpha$ inside $E^\times$ cut out $D_\rho$ scheme-theoretically. Indeed, commuting with $P_F$ is exactly the condition defining $E^\times$ inside $\operatorname{GL}(L)$, and the tensor equations there define $G$. These equations are $C_F$-equivariant for conjugation on $E^\times$. Applying $\omega_{\mot,F}$ therefore gives the stabilizer of the motivic tensors in $\End_{\Mot(k)}(H)^\times$. To see this directly, one can present units by pairs $(g,g')$ satisfying $gg'=g'g=1$, and use $g'$ on the dual factors by transposition. All the equations then come from equivariant polynomial maps, and their defining ideals are carried to the corresponding ideals by exactness and tensor compatibility. Identification~\eqref{eq:aut-invariants} carries their evaluations to the actions on the motivic tensors.

For a commutative $\Q$-algebra $R$ we compute tensor automorphisms using morphism spaces tensored with $R$. Restriction to $H$ identifies $\Aut^\otimes(M_s)(R)$ with this stabilizer over $R$. In fact a stabilizing unit gives automorphisms of every tensor word and finite direct sum. They commute with every image of a $G$-equivariant map between these constructions. This can be checked in a geometric fibre with an $S_F$-frame, where the unit acts through $G$ by the defining equations. The check is faithful after tensoring the morphism spaces with $R$ by flatness over $\Q$. Since $V^\vee$ is faithful and $G$ is reductive in characteristic zero, every representation is a direct summand of such a sum. Commutation with the projectors and the maps between the summands gives the unique extension to a tensor automorphism.

Pullback gives an algebra isomorphism
\[
 \End^0_k(A)^{\mathrm{op}}\xrightarrow{\ \sim\ }\End_{\Mot(k)}(H).
\]
For clarity, fix $\ell\ne p$. The realization on morphisms is injective after scalar extension to $\Q_\ell$. Indeed, by rigidity it suffices to consider maps from the unit, and a basis of these maps embeds a direct sum of units into the object by semisimplicity. Every endomorphism of $H$ is represented by a correspondence defined over a finite field of definition of $A$ after enlargement. Its realization thus commutes with a power of Frobenius. By Tate's isogeny theorem \cite{Tate} over that finite field it belongs to the image of the indicated pullback after tensoring with $\Q_\ell$. The same theorem gives injectivity, taking a common field of definition for any finite list of endomorphisms of $A$. Faithful flatness gives the asserted rational isomorphism.

On groups we use $j\mapsto(j^{-1})^*$. Preserving the tensors is equivalent for a unit and its inverse. By Lemma~\ref{lem:tensors} these equations in the two realizations are precisely those of \cite[\S 5.1.8]{KSZ}, and they detect the motivic equations by faithfulness. This remains true with coefficients in $R$, since the maps on morphism spaces stay injective upon tensoring over $\Q$. For the crystalline equations we can also extend $\Qp^\ur$ to $\bQ$ faithfully. This identifies the stabilizer with $I_{x_s}$ as a group functor.

\smallskip
\noindent\emph{The gerb group.}
Over $\Qb$ the automorphism group of the morphism $\phi_s$ is the centralizer of its band image, hence $D_{\rho,\Qb}$. For a lift of $\gamma\in\GalQ$ to the gerb, write $t_\gamma$ for the $S_F$-component of its image by $\Psi_F$. Commutation with the image of the lift gives the descent action
\[
 g\longmapsto\rho(t_\gamma)\gamma(g)\rho(t_\gamma)^{-1}.
\]
Changing the lift multiplies $t_\gamma$ by a band element, which acts trivially here. The action is therefore that of the cocycle $u_\gamma=\pi_F(t_\gamma)$ in \eqref{eq:lr}. Descent of the above equations in $E^\times$ gives $I_{\phi_s}\simeq{}^{\omega_{\lr,F}}D_\rho$.

\smallskip
\noindent\emph{Local coordinates.}
The map from $I_{\phi_s}$ to $I_{x_s}$ is the restriction of $\beta_F$ on $E$ to the two stabilizers. In the geometric frame, \eqref{eq:aut-invariants} reads an endomorphism as its matrix on $H$ by evaluation, giving the inverse-pullback action of \cite[\S\S 5.4.2--5.4.3]{KSZ}. In a gerb frame $y'$ the matrix of a group element $g$ is $\rho(y')^{-1}g\rho(y')$, as in \cite[\S 5.6.1]{KSZ}. These are the induced frames on $E$ since $S_F$ acts there by conjugation. Thus the coordinate $\pi_F(z_\ell)$ in \eqref{eq:a} acts by $\Int(\rho(z_\ell))$.

At $p$ the gerb frame first makes the local morphism unramified. On $E$ the band is trivial, so the resulting descent is unramified with Frobenius $\Int(\rho(b_S))\sigma$. In particular the matrices of rational local elements in this frame are inertia-fixed and can be extended from $\Qp^\ur$ to $\bQ$. On the geometric side the Frobenius on $E$ in the crystalline frame is $\Int(\rho(d_S))\sigma$. By Lemma~\ref{lem:local} and \eqref{eq:a} the matrix of the comparison on $E$ over $\bQ$ is $\Int(\rho(a))$. Explicitly,
\[
 a b_S=d_S\sigma(a),\qquad
 \Int(\rho(a))\circ\Int(\rho(b_S))\sigma
 =\Int(\rho(d_S))\sigma\circ\Int(\rho(a)),
\]
using $a=a_0z_p$, \eqref{eq:a0} and $\sigma(z_p)=z_p$. This intertwines the two descents on the stabilizers. Only the comparison on $C_F$-representations has been used.
\end{proof}

\section{Toric frames and the Hodge-type theorem}\label{sec:frames}
Let $(G_1,X_1)$ be of Hodge type, and take $s_1=(T_1,i_1,h_1)$ as in \cite[\S 5.2.3]{KSZ}. For this section abbreviate $T_1$ to $T$, $S_F$ to $S$, $\phi_{s_1}$ to $\phi$, and $x_{s_1}$ to $x$. We view $T$ as a torus in $I_\phi$. This inclusion is rational because the group components of the transporters for $\phi$ belong to $T$ and act trivially on it.

\subsection{The discrepancy attached to a marking}
We recall the precise invariant used in \cite[\S 5.7]{KSZ}. A marking consists of a geometric frame $y\in Y(x)$ and a gerb frame $y'\in Y(\phi)$ with equal strict Kottwitz tuple and equal image in the enlarged component space $\pi^*(G_1,X_1)$. At $p$ we first work without a lattice condition. In particular $y'_p$ belongs to the $G_1(\Qp^\ur)$-torsor of elements of $G_1(\overline{\Q}_p)$ making the localized morphism unramified by conjugation, as in \cite[\S 5.6.1]{KSZ}. Denote the local identifications with the centralizers of the tuple by $\iota_{y,v'}$ and $\iota_{y',v'}$. The discrepancy of a rational isomorphism $f:I_x\to I_\phi$ is characterized by
\begin{equation}\label{eq:mark}
 \iota_{y,v'} f^{-1}
   =\iota_{y',v'}\Int(\tau_{v'}),\qquad \tau_{v'}\in I_\phi^\ad(\Q_{v'})
 \quad(v'\text{ finite}).
\end{equation}
For a marking such a pair $(f,\tau)$ exists with $\tau$ adelic. The ambiguity is rational inner conjugacy \cite[\S 5.7.2]{KSZ}. We seek a representative in the image of $S(\A_f)$, a stronger requirement than local innerness.

\subsection{Toric frames and integral structures}
\begin{lemma}[Functorial toric frames]\label{lem:torus}
The crystalline realization of $M_F$ admits an $S$-frame over
$\Qp^\ur$ which is integral for the connected N\'eron model in the
sense specified below. Under $r$ it gives a frame
$y_T\in Y(\Upsilon_{(T,h_1)})^\circ$. Its image in $Y_p(x)$ is the
one obtained from the crystalline comparison on the special abelian
variety. Away from $p$ the Betti frame gives the canonical
trivialization of $x$. A neutral adelic frame for $\Psi_F$ maps to a
neutral frame $y'_T$ for $\Psi_{T,h_1}$. These assertions are
compatible with projection down a finite tower of the fields $F$.
\end{lemma}
\begin{proof}
We construct the frames directly, before making any comparison of
the two rational fibre functors on the quotient.

\smallskip
\noindent\emph{Reciprocity germs in Betti coordinates.}
The torus $S$ is cuspidal. Indeed the $+1$-eigenspace of complex
conjugation on $X_*(S)\otimes\Q$ is the line spanned by the rational
cocharacter $w$. Let $[\rho_S]$ be the crystalline germ attached to
$\mu_S=-e$ by \cite[\S 4.3.13 and Proposition 4.3.14]{KSZ}.
Here two representatives of a germ agree on restriction to a common
finite extension of $\Qp$. For any map $a:S\to R$ of rational tori
with $R$ cuspidal, the pushed-forward germ is the reciprocity germ
for $a\mu_S$. In fact it has filtration cocharacter $-a\mu_S$ by
tensor functoriality. If $\delta$ represents the Frobenius class
for $[\rho_S]$, then $N_n(a(\delta))=a(N_n(\delta))$ is a rational
$p$-unit for sufficiently divisible $n$, since $a$ preserves the
maximal compact subgroups at all finite places away from $p$.
Thus the pushed-forward germ belongs to $\mathrm{Mot}_R$ of
\cite[Definition 4.3.11]{KSZ}. The assertion follows from
Propositions 4.3.12 and 4.3.14 there. In particular
$r_*[\rho_S]=[\rho_{(T,h_1)}]$ by \cite[\S 5.5.1]{KSZ}.

For each CM type $\Phi$ of $F$, take a polarized CM abelian variety
of that type up to isogeny. Its rational homology is an $F$-line.
For a trace polarization the torus
\[
  T_\Phi=\{a\in R_F\mid a\,c(a)\in\Gm\}
\]
acts by similitudes. It contains the Hodge homomorphism $\eta_\Phi$
and is maximal in the Siegel group by its dimension
$[F:\Q]/2+1$. Use a rational symplectic basis and a self-dual
reference lattice at $p$ to realize this Hodge structure at the
Siegel point represented by $(\eta_\Phi,1)$. Let $r_\Phi:S\to T_\Phi$
carry $\mu_S$ to $\mu_{\eta_\Phi}$. By the preceding paragraph and
\cite[\S 5.5.1]{KSZ}, in the Betti trivialization the actual
$p$-adic Galois action on $H^1$ is given as a germ by
$r_\Phi\rho_S$ acting on the dual of homology. This also holds
for $s_1$ with the trivialization $\mathrm{triv}_{s_1,p}$ of
loc.\ cit. Take one finite extension $K/\Qp$ over which all these
equalities hold and all the abelian varieties have good reduction.

\smallskip
\noindent\emph{Identification of rational realizations.}
Index $\Phi$ by the action of $F$ on the tangent space and let $F$
act on $H^1$ by pullback. The embeddings occurring in $H^{1,0}$ are
exactly those in $\Phi$, since pullback on invariant differentials
is the transpose of the tangent action. Let $h_\Phi\in X^*(S)$ be
the character on the line for the identity embedding. The line
for $u\in\Gamma$ has character $u h_\Phi$, with
$(u h_\Phi)(g)=h_\Phi(u^{-1}g)$. Since $-\mu_S=e$, the first
Hodge index of this line is
\[
  \langle u h_\Phi,-\mu_S\rangle
  =(u h_\Phi)(1)=h_\Phi(u^{-1})=\mathbf1_\Phi(u).
\]
Thus $h_\Phi(g)=\mathbf1_\Phi(g^{-1})$. Inversion permutes CM types,
so all their indicators occur. Differences of indicators for types
that differ at one conjugate pair generate the weight-zero lattice.
Together with any one indicator of weight one they generate $X^*(S)$.
Hence the sum of these $H^1$'s is a faithful tensor generator for $S$.

Write $K^{\rm nr}$ for the maximal unramified subfield of
$K$. On the generator, crystalline comparison identifies
$D_{\mathrm{cris}}$ of the representation defined by $\rho_S$
with crystalline cohomology of the reduction over $K^{\rm nr}$.
On tensor words every rational $S$-equivariant map is a Hodge tensor
after dualizing its source. Lemma~\ref{lem:tensors}, applied also
to the special abelian variety of $s_1$, identifies its image under
this comparison with the realization of its reduction. For any
given map one may enlarge $K$ and then pass to $\Qp^\ur$.
Equivariant Hom spaces commute with scalar extension, so the same
compatibility holds for $\Qp$-linear combinations of these maps.
The generator remains faithful over $\Qp$, so every representation
of $S_{\Qp}$ is a direct summand of a finite sum of these scalar-extended
tensor words, allowing duals. Applying the compatibility to the
projectors and the maps between summands identifies the unramified form
of the crystalline realization of $M_F$ with the functor obtained
from $[\rho_S]$ on $\Rep_{\Qp}(S)$, with the prescribed
identification on $V^\vee$.
Here the crystalline realization over $\Qp^\ur$ is obtained by
using finite fields of definition as in \cite[\S 5.1.6]{KSZ}.
Its extension to $\bQ$ is the usual completed realization.

\smallskip
\noindent\emph{The integral structure and its functoriality.}
Write $\Upsilon_S=\Upsilon_{[\rho_S]}$ for the integral isocrystal
with $S^\circ$-structure of \cite[\S 4.4.12]{KSZ}. The purity
hypothesis for connected N\'eron models holds by \cite[\S 4.4.6
and Lemma 4.4.7]{KSZ}. Here the connected N\'eron model is the identity component of
the locally finite type N\'eron model. The rationalization of $\Upsilon_S$ is the
functor just compared, by \cite[\S 4.4.1(i)]{KSZ}. An integral
frame means an element $y_S\in Y(\Upsilon_S)^\circ$, a nonempty
$S^\circ(\Zp^\ur)$-torsor by \cite[\S 4.2.5]{KSZ}. Its Frobenius
matrix $d_S$ satisfies $w_S(d_S)=[-\mu_S]$ by
\cite[Corollary 4.4.15]{KSZ}.

The map $a$ above extends to $a^\circ:S^\circ\to R^\circ$
by the N\'eron mapping property and connectedness on the special
fibre. Enlarge $K$ so that $\rho_S(\Gal(\overline{\Q}_p/K))$
lies in $S^\circ(\Zp)$. For $L\in\Rep_{\Zp}(R^\circ)$, restriction
along $a^\circ$ leaves the underlying lattice unchanged. The
Galois action on this lattice via $\rho_S$ is exactly that via
$a\rho_S$ on $L$. Hence, with $M_{\mathrm{cris}}$ as in
\cite[\S 4.4.1]{KSZ}, we have
\[
 \Upsilon_S((a^\circ)^*L)
   \ \simeq\ M_{\mathrm{cris}}(L_{a\rho_S})
             \otimes_{\OO_{K^{\rm nr}}}\Zp^\ur
   \ \simeq\ \Upsilon_{[a\rho_S]}(L).
\]
Both identifications use the same Galois lattice and are natural
in $L$, compatible with tensor products and with rational Frobenius.
Independence of the uniformizer and compatibility with enlarging
$K$ follow from \cite[\S 4.4.1(iv) and \S 4.4.12]{KSZ}.
Thus restriction of $y_S$ gives an integral frame with Frobenius
matrix $a(d_S)$. Applying this to $r$ gives $y_T$.

The next map
$Y(\Upsilon_{(T,h_1)})\to Y_p(x)$ uses the rational inclusion
$T\hookrightarrow G_1$ and the identification determined by
$\mathrm{triv}_{s_1,p}$ in \cite[Lemma 5.1.7 and (5.5.2.1)]{KSZ}.
On the faithful representation this identification is given by
\cite[(5.1.4.1)]{KSZ}, which refines the rational comparison above
and holds also for $p=2$. Therefore the resulting frame is the
claimed geometric frame. Integrality here is imposed in
$Y(\Upsilon_{(T,h_1)})$ as in \cite[Definition 5.5.3]{KSZ}.
The image in $Y_p(x)$ need not be integral for $\GG_1$, as
explained in \cite[\S 4.5.1]{KSZ}. Away from $p$ the Betti
identification followed by smooth proper base change gives
$\mathrm{triv}_{s_1,\A_f^p}$ by \cite[\S 5.5.1]{KSZ}.

Finally $r\Psi_F=\Psi_{T,h_1}$ by the universal construction.
The canonical bijection of \cite[Proposition 3.6.7]{Kisin} is
functorial in the torus and cocharacter, so the preimage of the
identity class maps into the corresponding preimage for $T$
in \cite[\S 5.6.4]{KSZ}. This gives $y'_T$ and
$w_S(b_S)=[-\mu_S]$ for the chosen neutral frame on $S$.
The transition $S_B\to S_F$ for $B\supset F$ carries
$-e_B$ to $-e_F$. The same arguments for this map give both
projections, since restrictions of representations compose and the
Betti and crystalline comparisons respect the summand maps.
\end{proof}

\subsection{Equality of the strict tuples}
The correction used by \KSZ\ to form the strict tuple is important because the frames live over an uncompleted unramified field. In the notation of \cite[(5.6.5.1)]{KSZ} write
\[
 c_T=\Psi^\square_{T,h_1}(c_{r_\phi})\in T^\circ(\bZ),
 \qquad
 \delta_T=c_T\,r(b_S)\,\sigma(c_T)^{-1}.
\]
It is $\delta_T$ that occurs in the strict tuple. The element $c_T$ belongs to the band image and hence centralizes $I_\phi$ over $\bQ$. It need not centralize $G_1$.

\begin{lemma}\label{lem:adjust}
Put $u_T=r(a_0)c_T^{-1}$. Then
\[
 u_T\in T^\circ(\Zp^{\ur}),\qquad
 u_T^{-1}r(d_S)\sigma(u_T)=\delta_T .
\]
The image of the geometric frame $(y_Tu_T,1)$ and the image of the unchanged neutral gerb frame $y'_T$ form a marking.
\end{lemma}
\begin{proof}
First $u_T\in T^\circ(\bZ)$ by \eqref{eq:a0} and the integrality of $c_T$. The displayed identity follows by substitution in \eqref{eq:a0}. For sufficiently divisible $n$ both $r(d_S)$ and $\delta_T$ have the same norm
\[
 N_n(r(d_S))=\gamma_{0,T,n}=N_n(\delta_T),
 \qquad N_n(b)=\prod_{i=0}^{n-1}\sigma^i(b).
\]
For the first equality use the Shimura--Taniyama computation in the proof of \cite[Proposition 5.5.5(ii)]{KSZ}. For the second use \cite[(5.6.1.1) and the proof of Proposition 5.6.5(i)]{KSZ}. In detail the norm of the change-of-frame identity telescopes to
\[
 \gamma_{0,T,n}
 =N_n(\delta_T)=u_T^{-1}N_n(r(d_S))\sigma^n(u_T)
 =u_T^{-1}\gamma_{0,T,n}\sigma^n(u_T).
\]
Cancellation in the commutative group $T(\bQ)$ gives $\sigma^n(u_T)=u_T$. Consequently $u_T$ lies in the connected integral group over the integers of the unramified extension of degree $n$, hence over $\Zp^\ur$.

The modified geometric frame is still integral in the sense of \cite[Definition 5.5.3]{KSZ}. By Propositions 5.5.5 and 5.6.5 of loc.\ cit.\ both strict tuples are $k(s_1,\delta_T)$ and both components are the image of $i_1h_1$. These are exactly the two conditions of a marking. In particular we have not replaced $y'_T$ by a frame with coefficients in the completion.
\end{proof}

\begin{prop}[Change of frames]\label{prop:frame}
For the diagonal pair associated to $s_1$, the marking just constructed has a representative in \eqref{eq:mark} of the form
\begin{equation}\label{eq:representative}
 \tau = \operatorname{pr}_{I_\phi^\ad}\bigl(r(z)\bigr),
 \qquad z\in S(\A_f),
\end{equation}
where $r$ is viewed as a map to $T\subset I_\phi$. The rational identification used here is $I_x\xrightarrow{f_{s_1}} I_\phi$.
\end{prop}
\begin{proof}
In the original coordinates Proposition~\ref{prop:aut} gives exactly \eqref{eq:mark} at $\ell\ne p$ with the image of $r(z_\ell)$. At $p$ it gives the conjugation by $r(a)$ over $\bQ$ before the adjustment. Replacing the geometric frame on the right by its translate by $u_T$ left-multiplies this conjugator by $u_T^{-1}$. In $T(\bQ)$ we obtain
\[
 u_T^{-1}r(a)=c_T r(z_p).
\]
The correction $c_T$ acts trivially on the band centralizer, as in \cite[\S 5.6.1, footnote 11]{KSZ}. To descend the equality, let $\mathbf k$ be the common strict tuple. For sufficiently divisible $n$, projection onto the identity factor of the restriction of scalars identifies $I_p(\mathbf k)_{\Q_{p^n}}$ with the centralizer of $N_n(\delta_T)$ in $(G_1)_{\Q_{p^n}}$ by \cite[\S 5.2.1]{KSZ}. Our matrix computation takes place in this factor after extension to $\bQ$. It therefore proves equality of the two morphisms into $I_p(\mathbf k)$ over $\bQ$. Since $r(z_p)\in I_\phi(\Qp)$, both morphisms in \eqref{eq:mark} are defined over $\Qp$ and equality descends by faithful flatness. This is a calculation of the action on the centralizer. It never requires $\beta_F$ to be an isomorphism of fibre functors on all of $\Rep(S)$. The restricted product assertion follows from Proposition~\ref{prop:compare}.
\end{proof}

\subsection{The ordinary twist and the Hodge-type theorem}
Write $I=I_\phi$ and let $\operatorname{pr}:I\to I^\ad$ be the
adjoint projection. For this subsection we use only the ordinary
group
\[
  H(\phi)=I(\A_f)\backslash I^\ad(\A_f)/I^\ad(\Q)
\]
of \cite[\S 2.6]{KSZ}, where the left quotient is by the image.
For $\tau\in I^\ad(\A_f)$ write $S_\tau(\phi)$ for \eqref{eq:LR}
with $I(\Q)$ acting via $\Int(\tau)$.

\begin{lemma}[Removing a lifted conjugation]\label{lem:ordinary}
If $\tau=\operatorname{pr}(a)q$ with $a\in I(\A_f)$ and
$q\in I^\ad(\Q)$, then $S_\tau(\phi)$ and $S(\phi)$ are
$\Phi^\Z\times G_1(\A_f^p)$-equivariantly isomorphic.
\end{lemma}
\begin{proof}
Put $X(\phi)=X_p(\phi)\times X^p(\phi)$.
The automorphism $\Int(q)$ of $I$ is defined over $\Q$, so
$\Int(\tau)(I(\Q))=a I(\Q)a^{-1}$ inside $I(\A_f)$.
Use the left action of $I(\A_f)$ on $X(\phi)$ of
\cite[\S 2.4.7]{KSZ}. At each level the required map is
\begin{equation}\label{eq:translation}
 (a I(\Q)a^{-1})\backslash X(\phi)/K^p
       \longrightarrow I(\Q)\backslash X(\phi)/K^p,
 \qquad [x]\longmapsto [a^{-1}x].
\end{equation}
Indeed $a^{-1}(a\gamma a^{-1}x)=\gamma a^{-1}x$, and the
inverse is left translation by $a$. These maps commute with all
level projections and with right translation away from $p$.
In unramified coordinates the $p$-component acts through
$J_b(\Qp)$, the group of elements $j$ satisfying
$j^{-1}b\sigma(j)=b$. Thus
\[
 (jg)^{-1}b\sigma(jg)=g^{-1}b\sigma(g),\qquad
 (b\sigma)j=j(b\sigma).
\]
It preserves the lattice condition and commutes with $\Phi$.
Passing to the inverse limit gives the assertion, also in the
absence of an integral lift of the $p$-component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:hodge}]
Use the bijection constructed in the proof of
\cite[Theorem 5.9.9]{KSZ}. We recall the choices because the
vanishing of the ordinary class will be checked on the initial
pairs. Denote by $\mathcal J$ a conjugacy class of admissible
morphisms and by $\mathcal I$ a geometric isogeny class. Write
$\approx$ for equivalence under the cohomological twists of
\cite[\S 5.9]{KSZ}.

In every $\approx$-class on the gerb side choose one
$\mathcal J_0$ and a special representative $\phi_{s_1}$
by \cite[Theorems 3.3.3 and 3.3.9]{KSZ}. Pair it with the
isogeny class $\mathcal I_0$ of $x_{s_1}$. By
\cite[Corollary 5.8.9]{KSZ} this pair is amicable. In particular
its ordinary class may be computed with any weak marking, i.e.\
one for which the strict tuples agree, by
\cite[Lemma 5.7.3]{KSZ}. Proposition~\ref{prop:frame}
computes a representative $\operatorname{pr}(r(z))$ for this
pair. Since $r(z)\in T(\A_f)\subset I_{\phi_{s_1}}(\A_f)$,
the ordinary class is trivial.

Extend the pairing on this $\approx$-class by sending
$\mathcal J_0^\beta$ to $\mathcal I_0^\beta$ for the simultaneous
twists $\beta$ of \cite[\S\S 5.9.5--5.9.9]{KSZ}. The cited
construction yields a bijection and every resulting pair is
amicable. By \cite[Theorem 5.9.6]{KSZ} their refined classes
correspond. To see compatibility with passage to $H$, use
\cite[(5.3.7.3)]{KSZ}. In this presentation one enlarges the left
subgroup in $H^1(\A_f,Z_{I_{\scv}})$ from the image of
$H^0_{\ab}(\A_f,I)_\pi$ to the image of $H^0_{\ab}(\A_f,I)$,
leaving the rational subgroup on the right unchanged. Both images
use the same morphism of complexes
\mbox{$[Z_{I_{\scv}}\to Z_I]\to[Z_{I_{\scv}}\to 1]$}.
The quotient map thus commutes with the canonical identifications
of \cite[\S\S 2.6.15 and 5.3.7]{KSZ}. Consequently the ordinary
class of every paired $(\mathcal I,\mathcal J)$ is trivial.

For $\phi\in\mathcal J$ choose a marking $m$ of this pair.
Proposition 5.7.8 of \cite{KSZ} gives an equivariant bijection
$\mathcal I\simeq S_{\tau_m}(\phi)$. Triviality in $H(\phi)$
is exactly the factorization in Lemma~\ref{lem:ordinary}.
Composing with \eqref{eq:translation} at all levels and taking
the disjoint union over the paired classes proves \eqref{eq:target}.
The cohomology assertion is \cite[Theorem 2.5.7]{KSZ}.
\end{proof}

Since \eqref{eq:translation} can change connected components, the transfer to abelian type requires the finer calculation of $z$ in Sections~\ref{sec:char}--\ref{sec:half}.

\section{The discrepancy on a fixed quotient torus}\label{sec:char}
\subsection{Independence of choices}
Temporarily put aside the Hodge embedding and work at an arbitrary finite level $F_0$ of Section~\ref{sec:quotient}. Define the topological abelian group
\begin{equation}\label{eq:class}
 \mathcal D_{F_0}=
 C_{F_0}(\A_f)\big/
 \bigl(C_{F_0}(\Q)\cdot\pi_{F_0}(S_{F_0}^\circ(\Zp))\bigr).
\end{equation}
The last factor is supported at $p$. Take the class $\epsilon_{F_0}$ of $\pi_{F_0}(z)$ in \eqref{eq:class} for the choices of Proposition~\ref{prop:compare}. Equivalently, it is the class of the discrepancy between $\beta_{F_0}$ and the adelic local origins of Lemma~\ref{lem:local}. The use of $\pi_{F_0}(S_{F_0}^\circ(\Zp))$ at $p$ retains the integral frame condition. This is the extra comparison problem after obtaining rational points of the isomorphism torsor, cf.\ \cite[Remark 7.4]{Gerbes}.

\begin{lemma}\label{lem:independence}
The class $\epsilon_{F_0}$ does not depend on these choices. It is the projection of $\epsilon_F$ for every finite Galois CM enlargement $F/F_0$.
\end{lemma}
\begin{proof}
Abbreviate $S_{F_0}$ to $S$. A change of global comparison multiplies the discrepancy by a rational $C_{F_0}$-point. Compare two choices of frames. The geometric frames agree away from $p$ by their Betti construction, and at $p$ differ by right translation by $u\in S^\circ(W)$. For the gerb frames the change is right translation by $t v$, with $t\in S(\Q)$ diagonal and $v\in S^\circ(\Zp^\ur)$ supported at $p$, by the joint neutral orbit of \cite[\S 5.6.4]{KSZ}. Here $S(\Q)$ is closed in $S(\A_f)$ since $S$ is cuspidal.

At $p$, the new Frobenius matrices are $u^{-1}d_S\sigma(u)$ and $v^{-1}b_S\sigma(v)$. Thus $u^{-1}a_0 v$ solves \eqref{eq:a0} for the new frames. All integral solutions differ from it by an element of $S^\circ(W)^{\sigma=1}=S^\circ(\Zp)$. In the original frames the new origin therefore differs from the old one by $\pi_{F_0}(t^{-1})$ at all places, times a factor in $\pi_{F_0}(S^\circ(\Zp))$ at $p$. This proves independence. Projection from $F$ preserves geometric frames, neutral classes, and \eqref{eq:a0}. Projecting a rational point gives a rational point, so the independence just proved gives the last assertion.
\end{proof}

\subsection{Character separation}
Write $q_{F_0}:R_{F_0}\to C_{F_0}$ for the positive coordinate map of \eqref{eq:serre} followed by projection. For $F\supset F_0$ its analogue is compatible with $\Nm_{F/F_0}$. These norms occur before passing to the quotient. The weight factor is killed there.

\begin{lemma}\label{lem:separate}
If $\epsilon_{F_0}\ne1$, there is a continuous finite-order character $\chi_0$ of $\Gamma_{F_0}=\Gal(\Qb/F_0)$ satisfying $c\chi_0=-\chi_0$ such that at \emph{every} enlargement $F$ and for every comparison as above,
\begin{equation}\label{eq:notzero}
   \chi_0\bigl(\Art_{F_0}(\Nm_{F/F_0}\alpha)\bigr)\ne0
\end{equation}
whenever $(\alpha,t)\in R_F(\A_f)\times\A_f^\times$ maps to $z$ in \eqref{eq:serre}. Such lifts exist.
\end{lemma}
\begin{proof}
The lifts exist by Hilbert 90, using integral lifts at good places. The torus $C_{F_0}$ has compact real points since $c$ acts by $-1$ on its character lattice. Thus its rational points are closed and discrete in its finite adelic points, by discreteness in the full adeles and compactness at infinity. The denominator of \eqref{eq:class} is closed since its second factor is compact. This quotient is Hausdorff and has a basis of open subgroups at the identity, obtained from the finite adelic group.

The image of $R_{F_0}(\A_f)$ in the quotient is compact. Indeed it is the image of the finite ideles modulo $F_0^\times$, covered by finitely many translates of integral units by finiteness of the ideal class group. It contains $\epsilon_{F_0}$. Intersect it with an open subgroup missing $\epsilon_{F_0}$ and take a character of the resulting finite quotient nonzero on this element. Pullback and class field theory \cite{CFT} give a finite-order character $\chi_0$ as stated. We use arithmetic Artin maps, taking a uniformizer to arithmetic Frobenius at unramified places and adding $1$ at the infinite places. Since $q_{F_0}$ kills $R_{F_0^+}$, the product of an idele with its complex conjugate maps to $1$, giving anti-invariance. Finally $q_F(\alpha)=\pi_F(z)$ and Lemma~\ref{lem:independence} give \eqref{eq:notzero}.
\end{proof}

\subsection{Division of characters}
Let $K$ be the compositum of all CM fields in $\Qb$, and put $H_K=\Gal(\Qb/K)$ and $M=\Hom_{\rm cont}(H_K,\Q/\Z)$. We use the left action
\[
  (\gamma\chi)(h)=\chi(\gamma^{-1}h\gamma).
\]
Write $c$ also for the chosen complex conjugation in $\GalQ$. Fix a lift $\varphi$ of arithmetic Frobenius in the decomposition group at $p$ whose $p$-adic cyclotomic character has infinite order. This can be done by multiplying a lift by an element of inertia, because the local $p$-power cyclotomic tower is totally ramified. The operators $c,\varphi$ commute on $M$ since $c$ is central on $K$.

\begin{lemma}\label{lem:divide}
The image of $(1-\varphi)(1-c)$ on $M$ is exactly the subgroup on which $c$ acts as $-1$.
\end{lemma}
\begin{proof}
Choose compatible roots of unity and use Kummer theory over $K$, which contains all of them. At level $m$ the class of $x\in K^\times$ gives a character $[x]_m$ with values in $\frac1m\Z/\Z$. The natural action is twisted by the inverse cyclotomic character, so that $c[x]_m=-[\bar x]_m$. Suppose $c[x]_m=-[x]_m$. Then $x/\bar x=u^m$ for some $u\in K^\times$. The number $u\bar u$ is a positive root of unity, hence one. Hilbert 90 for $K/K^{\langle c\rangle}$ writes $u=v/\bar v$, making $y=x/v^m$ real. Consequently
\[
     [x]_m=[y]_m=[y^2]_{2m}=(1-c)[y]_{2m}.
\]
This handles also the $2$-primary part.

For surjectivity of $1-\varphi$ work at a prime $\ell$. Each class $[x]_{\ell^j}$ lies in the divisible subgroup given by the image of $\Q_\ell/\Z_\ell$ under $1/\ell^i\mapsto[x]_{\ell^i}$. Take $r>0$ with $\varphi^r x=x$. On this subgroup $1-\varphi^r$ is multiplication by $1-\chi_{\rm cyc,\ell}(\varphi)^{-r}\ne0$. Indeed the cyclotomic value at $\ell\ne p$ is $p$, and at $p$ we made the indicated choice. Multiplication by a nonzero $\ell$-adic integer is surjective on this divisible $\ell$-group. Factoring $1-\varphi^r$ through $1-\varphi$ proves the claim. Commutativity finishes the proof.
\end{proof}

\begin{prop}\label{prop:divide}
For the character of Lemma~\ref{lem:separate} there is a finite Galois CM extension $F\supset F_0$ and a finite-order character $\xi$ on $\Gamma_F=\Gal(\Qb/F)$ satisfying
\begin{equation}\label{eq:divide}
 \chi_0|_{\Gamma_F}=(1-\varphi)(1-c)\xi,\qquad
 \xi|_{\Gamma_{F_w}}=0\quad(w\mid p).
\end{equation}
The equality is in the character group of $\Gamma_F$ with the above left action.
\end{prop}
\begin{proof}
Take a preimage of $\chi_0|_{H_K}$ by Lemma~\ref{lem:divide}. Choose an open normal subgroup $U_0\subset\GalQ$ whose intersection with $H_K$ is in the kernel of this preimage. It extends to $H_KU_0$ via $H_KU_0/U_0\simeq H_K/(H_K\cap U_0)$. Restrict to a common finite Galois CM level containing $F_0$. The difference in \eqref{eq:divide} is now a finite character trivial on $H_K$. It vanishes after another finite CM enlargement by Galois correspondence in $K$.

Finally let $N_0$ be the fixed field of $U_0$. A finite totally real Galois field can be chosen so that its completion at $p$ contains the chosen completion of $N_0$. To see this approximate a separable monic defining polynomial of that completion over $\Qp$ at $p$ and a polynomial of the same degree with distinct real roots at infinity by one rational monic polynomial. Use Krasner's lemma at $p$ and take the splitting field. Adjoining this totally real field preserves the CM property. The local Galois group of the resulting $F$ at $p$ is contained in $U_0$, and normality treats all places over $p$. This proves both assertions.
\end{proof}
\subsection{The period to be computed}
Fix this $F$, put $s=\varphi|_F$ and use the same letter $c$ for its restriction. Define a character of $S_F$ and its associated rational torus map by
\begin{align}
 b_1&=\mathbf e_1-\mathbf e_c-\mathbf e_{s^{-1}}+\mathbf e_{cs^{-1}},
       & b:S_F&\longrightarrow R_F .\label{eq:b}
\end{align}
Here $\mathbf e_x$ is the characteristic function of $x\in\Gal(F/\Q)$ and $b^*(\mathbf e_x)=x b_1$. The weight and each sum over a coset of the decomposition group are zero. Hence there is a unique $\bar b:C_F\to R_F$ with $b=\bar b\pi_F$. On the image of $(\alpha,t)$ in \eqref{eq:serre} its value is
\begin{equation}\label{eq:period}
 b(z)=(1-s^{-1})(1-c)\alpha .
\end{equation}
In this formula subtraction of operators denotes division on ideles. Indeed the map on ideles associated with the basis vector $\mathbf e_x$ at the identity component is $\alpha\mapsto x(\alpha)$. For the left action on characters the transpose of $s^{-1}$ on ideles is $\varphi$, by equivariance of reciprocity. Hence \eqref{eq:divide} gives
\begin{equation}\label{eq:reduce}
 \chi_0\bigl(\Art_{F_0}(\Nm_{F/F_0}\alpha)\bigr)
   =\xi\bigl(\Art_F(b(z))\bigr).
\end{equation}
The right side in \eqref{eq:reduce} sees only the components away from $p$. Its computation occupies the next two sections.

\section{A reciprocity calculation on the gerb}\label{sec:gerbperiod}
\subsection{Data and conventions}
Fix $\xi$ as in Proposition~\ref{prop:divide}. Choose $N/\Q$ finite Galois containing $F$, through which $\xi$ factors over $F$, such that the places of $F$ over $p$ split completely in $N$. The normal closure of the extension cut out by $\xi$ works because all conjugates have trivial restriction over $p$. Put
\[
  \Delta=\Gal(N/\Q),\quad H=\Gal(N/F),\quad
  U=R_N,\quad V_0=R_F,\quad
  f:U\xrightarrow{\Nm_{N/F}}R_F\longrightarrow S_F\xrightarrow{b}V_0.
\]
Use the \emph{positive} coordinate cocharacter for the map $R_F\to S_F$ here. Let $\theta$ be the projection to $U$ of the universal special morphism for the positive coordinate cocharacter. By \cite[(3.1.3)--(3.1.5)]{Kisin} the band at $N$ and its map to $U$ are
\begin{align}
  Q^N&=(R_{N(\infty)}\times R_{N(p)})/\Gm,\qquad
  \rho:Q^N\to U,\quad (x_\infty,x_p)\mapsto x_p/x_\infty ,
  \label{eq:band}
\end{align}
where $N(v')$ is the fixed field of the chosen decomposition group $\Delta_{v'}$. The quotient is diagonal. Thus $X^*(Q^N)$ is the lattice of pairs of functions on the two coset spaces whose \emph{total} sum is zero. On the permutation basis
\[
 \rho^*\mathbf e_g=-\mathbf e_{g\Delta_\infty}+\mathbf e_{g\Delta_p}.
\]
In particular $f\rho=1$. Indeed the norm pullback of a translate
of $b_1$ is constant over each fibre above $\Gal(F/\Q)$.
Summing on a coset of $\Delta_{v'}$ amounts to summing on
the projected coset with a constant multiplicity. For $v'=\infty$
the projected sum vanishes by anti-invariance under $c$, and for
$v'=p$ it vanishes by the zero coset sums in \eqref{eq:b}.
The Galois cocycle $f\theta$ in $V_0$ is a coboundary by Hilbert 90. Write it as $d g_0$, with $d g_0(\gamma)=\gamma(g_0)/g_0$.

For $\ell\ne p$ let $y'_{U,\ell}$ trivialize $\theta\zeta_\ell$ by conjugation by its inverse, where $\zeta_\ell$ is the specified localization of the quasi-motivic gerb. Take components of an adelic frame. Then
\begin{equation}\label{eq:betaprime}
   \beta'_\ell=g_0 f(y'_{U,\ell})\in V_0(\Q_\ell).
\end{equation}
This product is rational locally because the group component of $\theta\zeta_\ell$ is $-d y'_{U,\ell}$ in additive cochain notation. The scalars form a prime-to-$p$ idele by the integral localizations and the restricted product condition. Write $\Art_F^p$ for the arithmetic Artin map with missing components set equal to $1$.

For a torus $T$ write $\widehat T=X^*(T)$. Represent $\xi$ by a Shapiro cocycle $A$ in $Z^1(\Delta,\widehat V_0\otimes\Q/\Z)$. For $v'=\infty,p$ choose $A_{v'}$ with $dA_{v'}=A|_{\Delta_{v'}}$, as justified below. A subscript $1$ on a vector in the regular permutation module refers to the coefficient at the identity.

\subsection{The reciprocity identity}
\begin{prop}[Gerb reciprocity]\label{prop:gerbperiod}
With these conventions,
\begin{equation}\label{eq:gerbperiod}
 \xi(\Art_F^p(\beta'))=\bigl(f^*(A_\infty-A_p)\bigr)_{1}
                  \quad\text{in }\Q/\Z .
\end{equation}
\end{prop}
\begin{proof}
\emph{The local primitives.}
The module
$\widehat V_0\otimes\Q/\Z$ is the permutation module on
$\Delta/H$ with coefficients in $\Q/\Z$. Under Shapiro,
restriction to $\Delta_{v'}$ gives the characters on the stabilizers
of the embeddings inducing the places above $v'$. At infinity
these stabilizers are trivial because $F$ is totally imaginary.
At $p$ they are trivial because all places above $p$ split
completely in $N/F$. This explains the existence of the primitives
$A_{v'}$ used in \eqref{eq:gerbperiod}.

Changing $A_{v'}$ by a $\Delta_{v'}$-invariant vector $D_{v'}$
changes its contribution up to sign by
\[
  (f^*D_{v'})_1
    =D_{v'}(1)-D_{v'}(c)-D_{v'}(s)+D_{v'}(sc)=0.
\]
Indeed, at the identity the coefficient of $x b_1$ is $b_1(x^{-1})$,
and pullback by the norm repeats the coefficients. At infinity
use invariance by $c$ and centrality of $c$ on $F$. At $p$ use
invariance by $s$. Replacing $A$ by $A+dD_0$ permits adding
the same $D_0$ to both primitives, leaving their difference unchanged.

We use continuous inhomogeneous cochains and write their values
additively, including those in tori. In degree zero
$dx(\gamma)=\gamma x-x$. The cup product of an $i$-cochain $x$
and a $j$-cochain $y$ pairs $x(\gamma_1,\ldots,\gamma_i)$ with
$\gamma_1\cdots\gamma_i y(\gamma_{i+1},\ldots,\gamma_{i+j})$
by evaluation. In particular
$d(x\smile y)=dx\smile y+(-1)^i x\smile dy$.

\smallskip
\noindent\emph{Integral lifts.}
Choose a lift $A_0\in C^1(\Delta,\widehat V_0\otimes\Q)$
of $A$. Then $m=dA_0$ is an integral $2$-cocycle representing
$\partial[A]$, where $\partial$ is the connecting map for
$0\to\Z\to\Q\to\Q/\Z\to0$ tensored with $\widehat V_0$.
Since $\widehat U$ is regular,
$H^1(\Delta,\widehat U\otimes\Q/\Z)=0$. Lift a primitive of
$f^*A$ to $B_0\in\widehat U\otimes\Q$. Then
\[
  a_1=f^*A_0-dB_0\in C^1(\Delta,\widehat U),\qquad
  da_1=f^*m,\qquad \rho^*a_1=-d\rho^*B_0 ,
\]
where the last equality uses $f\rho=1$.
At $v'=\infty,p$ choose a rational lift $\widetilde A_{v'}$ of
$A_{v'}$. The residue of $f^*\widetilde A_{v'}-B_0$ modulo
$\widehat U$ is $\Delta_{v'}$-invariant, since its differential
is zero modulo the lattice. Lift its value on each orbit to
a rational number to obtain an invariant vector $P_{v'}$.
Set
\[
  a_{v'}=f^*\widetilde A_{v'}-B_0-P_{v'},\qquad
  m_{v'}=A_0|_{\Delta_{v'}}-d\widetilde A_{v'}.
\]
Both cochains are integral, of degrees zero and one respectively.
On $\Delta_{v'}$ we have
$a_1=da_{v'}+f^*m_{v'}$ and $m=dm_{v'}$.

\smallskip
\noindent\emph{A finite level and an integral character of its band.}
Write $\mathfrak Q^L$ for the gerb at level $L$ with band $Q^L$.
Since the target of $\theta$ is the single neutral gerb of $U$,
choose a finite Galois $L\supset N$ and a representative
$\mathfrak Q^L\to\mathfrak G_U$ of $\theta$ as in
\cite[\S\S 2.1.13 and 2.2.8--2.2.9]{KSZ}. Here
$\mathfrak G_U$ denotes the split gerb of $U$.
Enlarging $L$ if necessary, the map on bands is
$\rho\omega_{L/N}$, since this equality holds on the pro-torus
and the target is of finite type. We use its pullback by the
transition from any larger level. The base group of these gerbs
is still $\GalQ$.

Put $d_p=|\Delta_p|$. We will take $N'\supset L$ finite Galois,
$r=[N'_p:N_p]$ and $n=rd_p=[N'_p:\Qp]$. For any prescribed
$M$ we can arrange $M\mid r$ by adjoining the roots of unity of
order $p^{d_p M}-1$ to $L$. Indeed $N'_p$ then contains the
unramified extension of $\Qp$ of degree $d_p M$. Write
$\omega=\omega_{N'/N}$ and $\rho'=\rho\omega$. By
\cite[(3.1.5)]{Kisin}, $\omega^*$ on the two permutation modules
repeats entries over a fibre, multiplying by $1$ at infinity
and by $r$ at $p$.

The entries of $\rho^*B_0$ on the infinite orbit have one common
residue modulo $\Z$, since $d\rho^*B_0$ is integral. Choose
a rational lift $k_\infty$ of this residue and put
\[
 k_p=-n k_\infty/2,\qquad
 \Lambda=-\omega^*\rho^* B_0+
          k_\infty\mathbf1'_\infty+k_p\mathbf1'_p .
\]
Here $\mathbf1'_{v'}$ is the indicator of the entire $v'$-orbit at
level $N'$. Take $r$ divisible enough to clear the denominators
of the $p$-entries and to make $k_p$ integral. The two constant
terms have total sum zero, since
\[
  [N':\Q]\,\bigl(k_\infty/2+k_p/n\bigr)=0.
\]
Thus $\Lambda\in X^*(Q^{N'})$, and $d\Lambda=\rho'^*a_1$ after
inflation. We fix the auxiliary lifts in this construction.

\smallskip
\noindent\emph{The global Brauer class.}
Choose a continuous set-theoretic section of
$\mathfrak Q^{N'}\to\GalQ$ taking $1$ to $1$, using
\cite[Definition 2.1.1(ii) and Remark 2.1.3]{KSZ}.
Write $s_\gamma$ for its value, $D(\gamma,\eta)=
s_\gamma s_\eta s_{\gamma\eta}^{-1}$ for its factor set and
$u(\gamma)\rtimes\gamma$ for its image under the chosen
representative of $\theta$. Here $u$ is a $U$-valued $1$-cochain,
distinct from the quotient cocycle of \eqref{eq:lr}.
Conjugation on the commutative kernel gives the canonical
$\Q$-form $Q^{N'}$ of \cite[\S 2.2.8]{KSZ}. Thus $D$ is a
$2$-cocycle for the usual Galois action. Multiplication
in the split gerb gives
\[
 du=\rho'D,\qquad fu=dg_0 .
\]
From now on all finite-group cochains are inflated to the
corresponding absolute groups. With values in $\Qb^\times$ put
\begin{equation}\label{eq:brauer}
 \mathcal B=u\smile a_1-D\smile\Lambda+g_0\smile m .
\end{equation}
The cochain is defined with integral characters. Its differential is
\[
  \rho'D\smile a_1-u\smile f^*m
     -D\smile\rho'^*a_1+fu\smile m=0
\]
by adjunction of evaluation and pullback. Changing $s_\gamma$ to
$t_\gamma s_\gamma$ replaces $(D,u)$ by $(D+dt,u+\rho't)$,
so the change in $\mathcal B$ is
$t\smile d\Lambda-dt\smile\Lambda=-d(t\smile\Lambda)$.
This also allows independent changes of section after localization.
Under further enlargement with the same initial lifts, $k_p$
scales by the additional local degree and $\Lambda$ pulls back.
Projecting a section at the new level and applying the preceding
identity therefore gives the same class. The calculation below
uses only the sum of the invariants away from $p$ and infinity
when the auxiliary lifts vary.

\smallskip
\noindent\emph{Finite places $\ell\ne p$, including ramified ones.}
Use the section induced by $\zeta_\ell$. Then $D=0$ and
$u=-dy'_{U,\ell}$. Since $da_1=f^*m$, we obtain
\[
 \mathcal B_\ell\equiv
 y'_{U,\ell}\smile f^*m+g_0\smile m
       =\beta'_\ell\smile m
            \pmod{\text{coboundaries}} .
\]
In this expression $\beta'_\ell$ is Galois fixed by
\eqref{eq:betaprime}. Put $K=\Q_\ell$ and write
$\beta'_\ell=(\beta'_w)_{w\mid\ell}$ in
$V_0(K)=\prod_{w\mid\ell} F_w^\times$.
For each $w$ choose an embedding $F\hookrightarrow\overline K$
inducing $w$. Its orbit $\Omega_w$ is
$\Gamma_K/\Gamma_{F_w}$. Restricting $\widehat V_0$ to $\Gamma_K$
gives $\bigoplus_{w\mid\ell}\Z[\Omega_w]$. On each orbit
Shapiro is restriction to the stabilizer followed by evaluation
at the chosen embedding. Hence $[A]$ maps to the localization
$\xi_w$ of $\xi$ and $[m]$ to $\partial\xi_w$, by naturality
of the connecting map.

To see the corestriction explicitly, return to multiplicative
notation on $\overline K^\times$. On the orbit $\Omega_w$ the
coefficient homomorphism for the cup product is
\[
  \Z[\Omega_w]\longrightarrow
     \prod_{x\in\Omega_w}\overline K^\times
     \longrightarrow\overline K^\times,\qquad
  (n_x)_x\longmapsto ((\beta'_x)^{n_x})_x
     \longmapsto\prod_x(\beta'_x)^{n_x},
\]
where $\beta'_x$ is the component at the embedding $x$.
Under Shapiro the first map is induced by
$a\mapsto(\beta'_w)^a$. The second is the product over the cosets
on the induced module, which gives corestriction
\cite[II, 1.11, 1.27(a), 1.29 and \S 4]{CFT}. Thus
\begin{equation}\label{eq:local-cor}
 [\mathcal B]_\ell=
 \sum_{w\mid\ell}\operatorname{Cor}_{F_w/K}
        (\beta'_w\smile\partial\xi_w)\qquad\text{in }\Br(K).
\end{equation}
By \cite[III, (30), Proposition 3.6 and Lemma 3.7]{CFT},
\begin{align*}
 \operatorname{inv}_K[\mathcal B]_\ell
   &=\sum_{w\mid\ell}\operatorname{inv}_{F_w}
                (\beta'_w\smile\partial\xi_w)\\
   &=\sum_{w\mid\ell}\xi_w\bigl(\Art_{F_w}(\beta'_w)\bigr).
\end{align*}
There is no degree factor in the first equality. In the second one
can use the cyclic extension cut out by $\xi_w$, whether ramified
or unramified. Our reciprocity sends a uniformizer to arithmetic
Frobenius in the unramified quotient. For the unramified cyclic
quotient of order $a$, lift the character sending Frobenius to
$1/a$ by $i\mapsto i/a$ for $0\le i<a$. Its differential is the
positive carry cocycle, so a uniformizer evaluates to $1/a$.
Summing these local invariants gives $\xi(\Art_F^p(\beta'))$.

\smallskip
\noindent\emph{The two exceptional places.}
At $v'=\infty,p$ substitute $a_1=da_{v'}+f^*m_{v'}$ and
$m=dm_{v'}$ into \eqref{eq:brauer}. The terms
$fu\smile m_{v'}+g_0\smile dm_{v'}$ equal $d(g_0\smile m_{v'})$,
and $u\smile da_{v'}=du\smile a_{v'}-d(u\smile a_{v'})$.
Consequently
\[
 [\mathcal B]_{v'}=[D\smile\lambda_{v'}],\qquad
 \lambda_{v'}=\rho'^*a_{v'}-\Lambda
    =-\rho'^*P_{v'}-k_\infty\mathbf1'_\infty-k_p\mathbf1'_p .
\]
The first
expression for $\lambda_{v'}$ proves integrality, and the second
proves local invariance. Write $\lambda_{v',*}$ for its entry at
the distinguished coset above $v'$. By \eqref{eq:band}, $\rho^*$
takes the negative sum on an infinite coset and the positive sum
on a $p$-coset. Since $P_{v'}$ is constant on $\Delta_{v'}$,
the transition rule gives
\[
  \lambda_{\infty,*}=2(P_\infty)_1-k_\infty,\qquad
  \lambda_{p,*}=-r d_p(P_p)_1-k_p .
\]

The localized extension class is the pushforward of the source
gerb class along its band homomorphism, by the localization
morphism of \cite[\S 2.2.8]{KSZ}. At infinity the distinguished
cocharacter pairs with $\lambda_\infty$ to give
$\lambda_{\infty,*}$ by \cite[(3.1.3)--(3.1.5)]{Kisin}.
The real Weil extension has invariant $1/2=-1/2$ in $\Q/\Z$.
At $p$ the band map at denominator $n=[N'_p:\Qp]$ is the
distinguished cocharacter $\nu(p)_{N'}$ of loc.\ cit.
Choose a sufficiently divisible $n_1$ with $n\mid n_1$ so that
the localized morphism into $\mathfrak Q^{N'}(p)$ is represented
on $\mathfrak G_{p,n_1}$, the pullback of the Dieudonn\'e gerb at
that denominator \cite[\S 2.1.13 and Definition 2.2.2]{KSZ}.
At this level the cocharacter is $(n_1/n)\nu(p)_{N'}$.
The relation
$d_{\sigma,n_1}^{\,n_1}=p^{-1}\varsigma_{n_1}(\sigma^{n_1})$
in \cite[(2.2.1.1)]{KSZ} gives invariant $-1/n_1$ for the source.
Thus the contribution is
$-(n_1/n)\lambda_{p,*}/n_1=-\lambda_{p,*}/n$,
also when $N'_p/\Qp$ is ramified.

The sum at the two exceptional places is consequently
\[
 -\frac{\lambda_{\infty,*}}{2}-\frac{\lambda_{p,*}}{n}
 =-(P_\infty)_1+(P_p)_1+\frac{k_\infty}{2}+\frac{k_p}{n}
 =-(P_\infty)_1+(P_p)_1 .
\]
Global Brauer reciprocity \cite[VIII, Theorem 4.2]{CFT} now yields
\[
 \xi(\Art_F^p(\beta'))=(P_\infty-P_p)_1
       =\bigl(f^*(A_\infty-A_p)\bigr)_1\quad\text{in }\Q/\Z .
\]
In the last equality, subtract the defining equations of
$a_\infty$ and $a_p$ and reduce modulo the lattice. The common
$B_0$ cancels. This proves \eqref{eq:gerbperiod}.
\end{proof}

\section{Comparison with the half-transfer}\label{sec:half}
\subsection{The geometric scalar}
Choose representatives $w_x\in\GalQ$ for the embeddings $x$ of $F$ with $w_1=1$ and $w_{cx}=c w_x$. We identify an embedding with the corresponding element of $\Gal(F/\Q)$. A Shapiro cocycle with the conventions of Section~\ref{sec:gerbperiod} is
\begin{equation}\label{eq:shap}
 A_\gamma(x)=\xi(w_x^{-1}\gamma w_{\gamma^{-1}x}).
\end{equation}
It factors through $\Delta$ in the variable $\gamma$. In particular $A_c=0$ and we may use $A_\infty=0$.

For a CM type $\Phi_i$ of $F$ take a CM abelian variety $A_i$ over $\Qb$ of that type, with the type indexed by the action on the tangent space. Give $H^1$ its $F$-action by pullback and the conjugate variety the transported action. The conjugate $ {}^{\varphi}A_i$ has type $s\Phi_i$. By the computation
in Lemma~\ref{lem:torus}, the character at the identity embedding
for this type satisfies
$h_{s\Phi_i}(g)=\mathbf1_{\Phi_i}(s^{-1}g^{-1})=h_{\Phi_i}(gs)$.
Thus
\[
  W_{\Phi_i}=\HHom_F\bigl(H^1({}^{\varphi}A_i), H^1(A_i)\bigr)
\]
has identity character $h_{\Phi_i}(g)-h_{\Phi_i}(gs)$. It is a representation of $C_F$. On the reductions a rational generator as an $F$-line is pullback by relative $p$-Frobenius
\[
 \Pi_i:(A_i)_k\longrightarrow({}^{\varphi}A_i)_k .
\]
Here one takes good reduction over a finite extension and the conjugate model on the right. The action of $\varphi$ on the residue field is the $p$-power map. The isogeny is $F$-linear for the transported action, and its pullback is invertible in rational motives.

Take $\Phi_1$ containing $1$, and $\Phi_2$ obtained by replacing $1$ with $c$. The $F$-line
\[
             W_b=W_{\Phi_1}\otimes_F W_{\Phi_2}^{\vee_F}
\]
has identity character $b_1$ of \eqref{eq:b}. The notation $\vee_F$ means the $F$-linear dual.
Let $F_{\rm std}$ denote the rational vector space $F$ with
$R_F$ acting by multiplication. A choice of Betti $F$-basis
identifies $W_b$ with $\bar b^*F_{\rm std}$ as a $C_F$-representation
with $F$-action. Indeed the character on the $x$-summand after
extension to $\Qb$ is $x b_1$ in both cases. The change of
basis between any two such identifications belongs to $F^\times$. Write $\beta_{\mot,\ell}$ for the coordinate of the generator $\Pi_1^*\otimes(\Pi_2^*)^{-1}$ in the geometric frame, with the inverse denoting the dual basis. Fix rational Betti bases to read the coordinates. A change of basis is in $F^\times$ and does not change the Artin evaluation away from $p$ because $\xi$ is locally trivial at the omitted places.

\begin{prop}[Geometric reciprocity]\label{prop:half}
For the arithmetic convention of \eqref{eq:reduce},
\begin{equation}\label{eq:half}
 \xi(\Art_F^p(\beta_{\mot}))=-A_\varphi(s)+A_\varphi(sc)
                    =\bigl(f^*(A_\infty-A_p)\bigr)_1 .
\end{equation}
\end{prop}
\begin{proof}
Use the main theorem of complex multiplication over $\Q$ in its full automorphism form, \cite[Theorem 10.2(b)(ii), Lemma 10.5 and Proposition 10.6]{CMnotes}. Extend $\varphi$ to $\C$ if needed. For a type $\Phi_i$ it gives on rational Tate modules the map induced by $\varphi$ as an $F$-linear rational Betti isomorphism composed with multiplication by an idele $a_i$. With \emph{geometric} Artin as in loc.\ cit.,
\[
    \Art_F^{\rm geom}(a_i)
        =\prod_{x\in\Phi_i} w_{s x}^{-1}\varphi w_x
                \quad\text{in }\Gamma_F^\ab .
\]
For $\ell\ne p$ and $m\ge1$ the $\ell^m$-torsion of each
good-reduction model is finite \'etale. The reduction of
$\varphi$ on the residue field is $x\mapsto x^p$, so with the
conjugate model on the target one has
\[
 \operatorname{sp}_{{}^\varphi A_i}(\varphi P)
  =\Pi_i\bigl(\operatorname{sp}_{A_i}(P)\bigr),
 \qquad P\in A_i[\ell^m](\Qb).
\]
Taking the inverse limit gives the Tate module map of $\Pi_i$. Its pullback on $H^1$ is the transpose of the Tate module map. Multiplication by $a_{i,\ell}$ transposes to multiplication by $a_{i,\ell}$ on the trace dual, with the rational Betti factor absorbed into the chosen bases. Consequently the generator in the geometric frame has scalar $a_1/a_2$ away from $p$, up to $F^\times$. There is no inverse from this transpose. Inverting the Artin convention contributes a minus sign, by the convention immediately before \cite[Lemma 9.4]{CMnotes}. Cancelling the embeddings common to the types gives
\[
  -\xi(w_s^{-1}\varphi w_1)+\xi(w_{sc}^{-1}\varphi w_c)
       =-A_\varphi(s)+A_\varphi(sc).
\]
Since $\varphi$ lies in the chosen decomposition group, $A_\varphi=dA_p(\varphi)$. In the left permutation action its values at $s,sc$ are respectively $A_p(1)-A_p(s)$ and $A_p(c)-A_p(sc)$. By \eqref{eq:b},
\[
          (f^* A_p)_1=A_p(1)-A_p(c)-A_p(s)+A_p(sc).
\]
With $A_\infty=0$ this proves the second equality, including when some of the displayed indices coincide.
\end{proof}

\subsection{The same line in the two comparisons}
\begin{proof}[Proof of Theorem~\ref{main:period}]
Suppose $\epsilon_{F_0}\ne1$. Fix $\chi_0$ as in
Lemma~\ref{lem:separate}. Take $F$ and $\xi$ as in
Proposition~\ref{prop:divide}, and choose $N$ as in
Section~\ref{sec:gerbperiod}. Choose $B'/B/F$ with both relative
local degrees even at $p$ as in Proposition~\ref{prop:compare}.
We specify the frames before choosing the rational comparison.

\smallskip
\noindent\emph{Two projections of one representative.}
Put $J=NB'$. We need only the induced tori $R_J,R_N$ at the
possibly non-CM levels $J,N$. For a CM level $E$ write
$\lambda_E^+:R_E\to S_E$ for $t\mapsto[t]$ in \eqref{eq:serre}
and $\lambda_E^-$ for $t\mapsto[t]^{-1}$. Thus
$q_F=\pi_F\lambda_F^+$ and $f=\bar b\,q_F\Nm_{N/F}$, with
$b=\bar b\pi_F$. Let $t_{B'/F}:S_{B'}\to S_F$ be the transition
map. On $R_J$ we have
\begin{equation}\label{eq:normsign}
 b\,t_{B'/F}\lambda_{B'}^-\Nm_{J/B'}
       =\operatorname{inv}_{V_0}\circ f\circ\Nm_{J/N},
\end{equation}
where $\operatorname{inv}_{V_0}$ is inversion on $V_0=R_F$.
Indeed $t_{B'/F}\lambda_{B'}^+=\lambda_F^+\Nm_{B'/F}$,
and transitivity gives $\Nm_{J/F}$ through either intermediate
field. The minus sign on $\lambda_{B'}^-$ accounts for the
inversion.

Take an actual adelic representative $y'_J$, including its
$p$-component, of the neutral class for the positive coordinate
cocharacter of $R_J$. Use the two frames
\[
  y'_U=\Nm_{J/N}(y'_J),\qquad
  y'_{S_{B'}}=\lambda_{B'}^-\Nm_{J/B'}(y'_J).
\]
The norm takes the cocharacter at an embedding to the cocharacter
at its restriction, since its pullback on characters sums over
the extensions of that embedding. Thus the two maps take the
positive coordinate at $J$ to the positive coordinate at $N$
and to $-e_{B'}$, respectively. By \cite[Proposition 3.6.7]{Kisin}
the two classes are neutral. For the induced tori this statement
uses the closure of the rational subgroup. Its image in
$S_{B'}(\A_f)$ lies in $S_{B'}(\Q)$, which is closed by
cuspidality. The resulting orbit on $S_{B'}$ is therefore the
one used in Lemma~\ref{lem:local}. The equality
\eqref{eq:normsign} on frames holds for the representatives
themselves because we used the same $y'_J$.

Use this $y'_{S_{B'}}$ in Lemma~\ref{lem:local}, choose the
geometric frames there and project all these choices down the
tower $B'/B/F$. Apply Proposition~\ref{prop:compare} to obtain
$\beta_F$ and $z$ satisfying \eqref{eq:a}. In particular
$y'_{S_F}=t_{B'/F}(y'_{S_{B'}})$, and for $\ell\ne p$,
\[
  b(y'_{S_F,\ell})=h_\ell^{-1},\qquad
  h_\ell=f(y'_{U,\ell}).
\]

\smallskip
\noindent\emph{The descended line and its local coordinates.}
Fix the identification $W_b\simeq\bar b^*F_{\rm std}$ of
Section~\ref{sec:half}. We write its split space as
$F\otimes_\Q\Qb$. For a lift $\widetilde\gamma$ of $\gamma\in\GalQ$,
let $t_{\widetilde\gamma}$ be the torus component of
$\theta(\widetilde\gamma)$. The value $f(t_{\widetilde\gamma})$
depends only on $\gamma$, by $f\rho=1$. The universal morphisms
for $R_N$ and $S_F$ are projections of the same $\psi$ of
\cite[\S 2.2.9]{KSZ}. Applying the negative coordinate map
to the norm to $R_F$ therefore gives
$\bar b(u_\gamma)=f(t_{\widetilde\gamma})^{-1}$ in
\eqref{eq:lr}. The inversion is on the torus component. In
multiplicative notation the descent operator on $W_b$ is
\[
 v\longmapsto
 f(t_{\widetilde\gamma})^{-1}\gamma(v)
       =\left(\frac{\gamma(g_0)}{g_0}\right)^{-1}\gamma(v).
\]
Consequently $v$ is fixed exactly when $v/g_0$ is fixed by
ordinary scalar descent. This identifies
$\omega_{\lr,F}(W_b)=g_0 F$ inside $F\otimes_\Q\Qb$.

The frame $y_{\lr,\ell}$ maps a reference vector $v$ to
$h_\ell^{-1}v$. For $\gamma\in\Gamma_{\Q_\ell}$ the local
trivialization gives $\gamma(g_0)/g_0=h_\ell/\gamma(h_\ell)$.
Thus the inverse frame reads the rational generator as
\[
 y_{\lr,\ell}^{-1}(g_0)=h_\ell g_0=\beta'_\ell
           \in (F\otimes_\Q\Q_\ell)^\times .
\]
On the geometric side let $m_b$ denote $\Pi_1^*$ tensored with
the $F$-dual basis to $\Pi_2^*$. By construction
$y_{\mot,\ell}^{-1}(m_b)=\beta_{\mot,\ell}$. In particular both
scalars refer to the same reference $F$-line.

\smallskip
\noindent\emph{A single global scalar.}
Multiplication by every element of $F$ is an endomorphism of
$W_b$ in $\Rep(C_F)$. Naturality makes the rational map
$\beta_F(W_b)$ linear over $F$. Both values of the fibre functors
are one-dimensional over $F$, so there is one $q_0\in F^\times$
with $\beta_F(W_b)(g_0)=q_0m_b$. In the preceding frames
\eqref{eq:a} acts on $W_b$ by $\bar b(\pi_F(z_\ell))=b(z_\ell)$.
For every $\ell\ne p$ it follows that
\begin{equation}\label{eq:line-coordinates}
\begin{aligned}
 b(z_\ell)\,\beta'_\ell
   &= \bigl(y_{\mot,\ell}^{-1}\beta_F(W_b)y_{\lr,\ell}\bigr)
                         \bigl(y_{\lr,\ell}^{-1}(g_0)\bigr)\\
   &= y_{\mot,\ell}^{-1}(q_0m_b)
    = q_0\,\beta_{\mot,\ell}.
\end{aligned}
\end{equation}

Write $q_0^{(p)}$ for the idele with entries $q_0$ away from $p$
and infinity and $1$ elsewhere. The full principal idele of $q_0$
is killed by reciprocity. Its omitted factors contribute zero
under $\xi$, since $F$ is totally imaginary and
$\xi|_{\Gamma_{F_w}}=0$ at every $w\mid p$. Hence
$\xi(\Art_F(q_0^{(p)}))=0$. The same local vanishing lets us omit
the $p$-components of $b(z)$. Applying $\xi$ to the Artin image
of \eqref{eq:line-coordinates} gives
\[
 \xi(\Art_F(b(z)))
   =\xi(\Art_F^p(\beta_{\mot}))
       -\xi(\Art_F^p(\beta'))=0
\]
by \eqref{eq:gerbperiod} and \eqref{eq:half}, with the same
Shapiro cocycle and arithmetic convention. Finally take a lift
$(\alpha,t)$ of $z$ as in Lemma~\ref{lem:separate}.
Equation~\eqref{eq:reduce} contradicts \eqref{eq:notzero} at
this $F$. Thus $\epsilon_{F_0}=1$, as asserted.
\end{proof}

\section{The refined twist and transfer}\label{sec:transfer}
\subsection{Returning to the marking}
For $I=I_\phi$ let $I_{\scv}$ be the simply connected cover of its derived group. Write $\pi(G_1)$ for the component group used in \cite[\S 5.3]{KSZ}. We distinguish three quotients, with images understood on the left,
\begin{align*}
 \ttH(\phi)&=I_{\scv}(\A_f)\backslash I^\ad(\A_f)/I^\ad(\Q),\\
 \HH(\phi)&=\ker\bigl(I(\A_f)\to\pi(G_1)\bigr)
                 \backslash I^\ad(\A_f)/I^\ad(\Q),\\
 H(\phi)&=I(\A_f)\backslash I^\ad(\A_f)/I^\ad(\Q).
\end{align*}
They are abelian groups with surjections $\ttH\to\HH\to H$. A marking defines a class in $\HH$ by \cite[Lemma 5.7.3 and Definition 5.7.5]{KSZ}. Only $\ttH$ is visibly expressed entirely in terms of $I^\ad$. This is the group in which one chooses a lift for passage to abelian type.

\begin{prop}\label{prop:refined}
Subject to Theorem~\ref{main:period}, the marking in Proposition~\ref{prop:frame} has trivial class in $\HH(\phi)$.
\end{prop}
\begin{proof}
The composite $S_F\xrightarrow{r}T\subset I_\phi\to I_\phi^\ad$ factors over $\Q$ through $C_F$. Indeed $r j_F(P_F)$ is in the centre of $I_\phi$ by the band centralizer description and transporter descent. Thus the rational factor in \eqref{eq:class} gives a rational adjoint element, killed in the right quotient. By Theorem~\ref{main:period} we are left with the adjoint image of $r(k_p)$, supported at $p$, for $k_p\in S_F^\circ(\Zp)$.

Here is a direct way to see the role of the connected integral group. Replace the geometric toric frame in Lemma~\ref{lem:adjust} by its right translate by $r(k_p)$. This is still integral in $T^\circ$, and its Frobenius matrix is unchanged since $\sigma(r(k_p))=r(k_p)$ and $T$ is commutative. The strict tuple and the component therefore still agree with those of the unchanged neutral gerb frame. In \eqref{eq:mark} this change removes the remaining factor $r(k_p)$ by inverse conjugation, using the torus identifications of \cite[Lemma 5.8.12(i)]{KSZ}. The new representative is rational. Independence of the refined class from the marking \cite[Lemma 5.7.3]{KSZ} proves the assertion. Equivalently, the image of $T^\circ(\Zp)$ is trivial on components by functoriality of the Kottwitz homomorphism, \cite[Lemma 4.5.5 and \S\S 5.3.6--5.3.7]{KSZ}. No integral embedding of $T^\circ$ in $\GG_1$ is needed.
\end{proof}

\subsection{The zero lift}
\begin{proof}[Proof of Theorem~\ref{main:full}]
Let $(G_2,X_2)$ be the given target. Choose a dominating hyperspecial Hodge-type datum $(G_1,X_1)$ by \cite[Definition 6.1.1 and Proposition 6.2.1]{KSZ}. Write $G_0$ for the common adjoint group. Denote by $\approx$ the equivalence on admissible morphisms by the allowed cohomological twists of \cite[\S\S 2.6, 5.9]{KSZ}. This equivalence is coarser than conjugacy.

On the Hodge side take the pairing constructed in the proof of
Theorem~\ref{main:hodge}. Return to the markings before applying
\eqref{eq:translation}. Proposition~\ref{prop:refined} makes the
refined class zero for the initial diagonal pair in each
$\approx$-class. Under simultaneous twisting the refined classes
correspond by \cite[Theorem 5.9.6]{KSZ}. The entire section of $\HH$
is therefore zero. This is the step for which the point-set
bijection of Theorem~\ref{main:hodge} alone would not suffice.

In \cite[\S 5.10.7 and proof of Theorem 5.10.8]{KSZ} the first choice after forming this section is a lift to a section of $\ttH$ descending to the quotient by $\approx$. Choose the zero section. In the next choice of adelic representatives use the identity in each adjoint group. The resulting component-compatible bijection of Theorem 5.10.8(iii) has these representatives.

Finally \cite[\S 6.1.2]{KSZ} takes the fibre over a component and induces to the target. The two quotients $\AM(G_i)/{\approx}$ identify with $\AM(G_0)/{\approx}$ by \cite[Lemma 5.10.3]{KSZ}. The sheaf $\ttH$ on this quotient is common to the two data. The ordinary twist for the induced $\Phi_2^\Z\times G_2(\A_f^p)$-set is the image in $H_2$ of the chosen lift. It is zero. This gives \eqref{eq:target}, with the inverse limit in \eqref{eq:LR} taken after the rational quotient as required. The compactly supported cohomology assertion follows from \cite[Theorem 2.5.7]{KSZ}.
\end{proof}

\subsection{Scope of the argument}
The computation compares the actual normalized frames. Its conclusion does not assert that every finite adele of a Serre torus has trivial image in the relevant quotient. The proof uses the freedom to enlarge a CM field separately for a character, the compatibility of the integral origins under projection, and the common arithmetic reciprocity convention in \eqref{eq:gerbperiod} and \eqref{eq:half}. It supplies no choice-free identification of gerbes with all localizations at infinite level. The conclusion concerns the special-fibre point set in abelian type. A motivic description of families over arbitrary bases is a separate question.

\subsection*{Preparation of the draft}
OpenAI's ChatGPT contributed to the mathematical arguments,
including the construction of the comparison, the reciprocity
calculations and the proofs of the main statements. It was also
used to search references, check calculations and prepare the text.

\end{document}